\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{cite,enumitem,needspace}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The arithmetic Siegel--Weil formula for orthogonal Shimura varieties},pdfauthor={Qiyuan Gu}}
\usepackage[capitalise,nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\Crefname{definition}{Definition}{Definitions}
\Crefname{section}{Section}{Sections}
\Crefname{proposition}{Proposition}{Propositions}
\Crefname{lemma}{Lemma}{Lemmas}
\Crefname{theorem}{Theorem}{Theorems}
\Crefname{corollary}{Corollary}{Corollaries}
\numberwithin{equation}{section}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\HH}{\mathfrak H}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cD}{\mathcal D}
\newcommand{\cL}{\mathcal L}
\newcommand{\cH}{\mathcal H}
\newcommand{\cF}{\mathcal F}
\newcommand{\cI}{\mathcal I}
\newcommand{\cG}{\mathcal G}
\newcommand{\cE}{\mathcal E}
\newcommand{\cA}{\mathcal A}
\newcommand{\hdeg}{\widehat{\deg}}
\newcommand{\hc}{\widehat c_1}
\newcommand{\e}{\mathbf e}
\newcommand{\id}{\mathrm{id}}
\newcommand{\one}{\mathbf 1}
\newcommand{\ttt}{\mathsf t}
\newcommand{\vX}{v_X}
\newcommand{\ddc}{dd^c}
\newcommand{\bp}{\bar\partial}
\newcommand{\go}{G^\circ}
\newcommand{\radz}{\mathfrak r}

\DeclareMathOperator{\CT}{CT}
\DeclareMathOperator{\FP}{FP}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\GSpin}{GSpin}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Diff}{Diff}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\divi}{div}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Nm}{Nm}
\title{The arithmetic Siegel--Weil formula\\for orthogonal Shimura varieties}
\author{Qiyuan Gu\thanks{University of Chicago, Chicago, IL, USA. Email \texttt{phoenix1203@uchicago.edu}.}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove the arithmetic Siegel--Weil formula for \(n\)-dimensional orthogonal Shimura varieties over \(\Z\) at the level of a maximal even lattice. The central derivative of the incoherent Eisenstein series of genus \(n+1\) gives the arithmetic degrees for all Fourier indices and discriminant cosets, including the heights on a toroidal compactification and the arithmetic volume. Comparing relations between consecutive ranks from Borcherds products and Eisenstein series reduces the formula to the vanishing of modular forms of weight one. For every nonmaximal even lattice we exhibit a failure of the formula at a matrix of corank one.
\end{abstract}

\section{Introduction}

The Siegel--Weil formula identifies an average of theta series with an Eisenstein series. In Kudla's program, arithmetic intersections take the place of representation numbers. On an orthogonal Shimura variety of dimension \(n\), a tuple of \(n+1\) vectors imposes one more equation than the dimension of the generic fibre. Its arithmetic degree combines intersections in finite characteristic with a Green integral at infinity. Kudla's conjecture identifies these degrees with the Fourier coefficients of the central derivative of an incoherent Eisenstein series \cite[Problem~6, (6.6)]{KudMSRI}. Restriction to block diagonal matrices sums over the mixed pairings, giving the height pairings of special cycles of complementary arithmetic codimensions.

Let \(V\) be a rational quadratic space of signature \((n,2)\), \(n\ge0\), with quadratic form \(Q(x)=B(x,x)/2\). For an even lattice \(L\subset V\) put
\[
 D=L^\vee/L,\qquad G=\GSpin(V),\qquad
 K=G(\A_f)\cap C^0(\widehat L)^\times,\qquad
 r=n+1,\quad k=1+n/2 .
\]
Here \(L^\vee\) is the dual for \(B\), \(\widehat L=L\otimes\widehat\Z\), and \(C^0\) is the even Clifford algebra. Since \(K\) fixes \(D\) pointwise \cite[(2.2)--(2.3)]{HM}, we view \(\C[D^j]\) as the span of the \(K\)-invariant functions \(\varphi_{\boldsymbol\mu}=\one_{\boldsymbol\mu+\widehat L^j}\), \(\boldsymbol\mu\in D^j\). Let \(\vX\) be the signed volume \eqref{metric} of the complex Shimura variety \(X\) at level \(K\).

For \(\tau=u_0+iv\in\HH_r\) set \(\e(t)=\exp(2\pi i t)\) and \(q^T=\e(\tr(T\tau))\). Write \(A(T,v,\varphi)\) for the arithmetic degree defined in \eqref{defdegree} and \(E(\tau,s,\lambda_f(\varphi)\otimes\Phi_k)\) for the incoherent Eisenstein series with finite quadratic space \(V(\A_f)\) and positive definite Gaussian at infinity. We denote its \(T\)-th Fourier term by \(E_T\). Maximality is with respect to inclusion among lattices with integral \(Q\).

\begin{theorem}[Arithmetic Siegel--Weil formula]\label[theorem]{main}
If \(L\) is maximal, then for every \(\varphi\in\C[D^r]\) and every \(\tau\in\HH_r\) one has, coefficient by coefficient,
\begin{equation}\label{eqmain}
 \sum_{T\in\Sym_r(\Q)}A(T,v,\varphi)\,q^T
 =
 -\frac{\vX}{2}\left.\frac{\partial}{\partial s}
 E(\tau,s,\lambda_f(\varphi)\otimes\Phi_k)\right|_{s=0},
 \qquad 0<(-1)^n\vX<\infty .
\end{equation}
All heights and integrals in \cref{degrees} exist. The integral in \eqref{defG} continues meromorphically to a neighborhood of zero with at most a simple pole. The degrees are independent of the adapted basis, the cycle representatives and the alterations used to define them.
\end{theorem}

Bruinier and Zuffetti formulate this conjecture for a maximal even lattice of square-free discriminant \cite[\S6, Conjecture~6.2]{BZ}. \Cref{main} removes the restriction on the discriminant. The next theorem shows that maximality is necessary when the formula is required for all discriminant cosets.

\begin{theorem}[Necessity of maximality]\label[theorem]{converse}
For every nonmaximal even lattice \(L\) there are a positive semidefinite \(T\in\Sym_r(\Q)\) of rank \(n\) and a sum \(\varphi\) of distinct coset indicators in \(\C[D^r]\) such that for every \(v\in\Sym_r(\R)_{>0}\)
\[
 A(T,v,\varphi)=0,\qquad
 \left.\frac{\partial}{\partial s} E_T(\tau,s,\lambda_f(\varphi)\otimes\Phi_k)\right|_{s=0}\ne0 .
\]
In every summand \(\boldsymbol\mu:\Z^r\to D\) is nonzero on \(\ker T\cap\Z^r\), and no rational tuple contributes to the Green current. Thus the formula fails for at least one individual coset for every choice of a nonzero constant in place of \(-\vX/2\).
\end{theorem}

For \(Q(x,y,z)=xy-z^2\) take \(L=\Z\oplus\Z\oplus3\Z\) and \(\alpha=(0,0,1)+L\). At \(T=\diag(0,1)\) we get
\begin{equation}\label{explicitfailure}
 A(T,v,\varphi_{(\alpha,0)})=0,\qquad
 q^{-T}E'_T(\tau,0,\lambda_f(\varphi_{(\alpha,0)})\otimes\Phi_{3/2})
       =\log 3 .
\end{equation}
For an inclusion of prime index in a maximal lattice, \cref{nonmax} gives the derivative for each coset in the construction.

Gross and Keating expressed the proper intersection of three modular correspondences as a sum of local lengths and recorded the prediction, based on calculations of Kudla and Zagier, that the answer is a sum of Fourier coefficients of a genus-three derivative \cite[(1.11)--(1.13), (1.19)]{GK}. Kudla related the local heights of zero-cycles on quaternionic Shimura curves at infinity and at primes of good reduction to the corresponding terms of a genus-two derivative \cite[pp.~545--546]{Kud97}. This comparison explains the role of incoherence. At a nonsingular index the vanishing of a local Whittaker factor singles out the place at which differentiation can contribute a local height.

For CM elliptic curves of discriminant \(-q\) with \(q>3\) prime, Kudla, Rapoport and Yang identified the positive coefficients of a weight-one derivative with degrees \cite[Theorem~3]{KRY99}. Andreatta, Goren, Howard and Madapusi Pera computed the CM degrees for odd fundamental discriminant \cite[Theorem~4.5.1]{AGHMP}. Kudla, Rapoport and Yang \cite[Theorems~B and 1.0.4]{KRY} related the singular coefficients in genus two on quaternionic Shimura curves to derivatives in genus one. On \(X_0(N)\), Sankaran, Shi and Yang proved the genus-two identity for odd square-free \(N>3\) \cite[Theorem~2.14]{SSY}, and Zhu treated the nonsingular and singular terms at arbitrary level \cite[Theorem~1.2.1]{Zhu}, \cite[Theorem~1.2.3]{ZhuS}.

In higher dimension, Bruinier and Yang computed the archimedean contribution at nonsingular indices and the degrees of proper intersections at odd primes of good reduction \cite[Theorem~1.2]{BY}. Li and Zhang removed the proper intersection hypothesis in their semi-global formula \cite[Theorem~12.9.1]{LZ}. X.~Li proved its analogue over totally real fields of degree greater than one \cite[Theorem~1.3.1]{XLi}. Chen and Zhu proved the complete identity on the product of modular curves \cite[Theorem~1.2.1]{CZ}.
For even \(n\) and square-free discriminant, the formula occurs in the modularity theorem for arithmetic cycles on toroidal compactifications \cite[Theorem~1.2]{Gu}.

For unitary Shimura varieties, Li and Zhang proved an arithmetic Siegel--Weil formula for CM extensions unramified at finite places and split above \(2\), with the Schwartz function nonsingular at two split places \cite[Theorem~1.3.2]{LZU}. Over function fields, Feng, Yun and Zhang proved a higher derivative formula for nonsingular coefficients \cite[Theorem~1.1, (1.2)]{FYZ}. In their normalization, the degree of a virtual zero-cycle on the stack of Hermitian shtukas with \(a\) legs gives the \(a\)-th derivative at the centre with respect to \(s\log q_{\rm f}\), where \(q_{\rm f}\) is the size of the constant field.

For \(L\) maximal and \(n>0\) we use the normal flat integral model \(\cX=\cX_K\) over \(\Z\) of \cite[\S6]{HMP} and a projective toroidal compactification \(\overline{\cX}\) for a smooth cone decomposition. At the primes of \cite[Proposition~2.2.4]{HM} the model is regular. In dimension zero we use the integral CM curve of \cref{CMmodel}, with both complex embeddings. We take degrees over \(\Spec\Z\) and use stack multiplicities in all degrees and integrals.

Let \(\omega\) be the tautological line of weight one, extended canonically to the compactification, and put \(\cL=\omega^\vee\). In the realization of the domain \(\cD\) by isotropic lines \(\C z\), our metric and curvature conventions are \cite[(4.2.3)]{HMP}
\begin{equation}\label{metric}
 \|z\|_\omega^2=-\frac{B(z,\bar z)}{4\pi e^\gamma},\qquad
 \overline{\cL}=\overline{\omega}^{\,\vee},\qquad
 \Omega=c_1(\overline{\cL}),\qquad \vX=\int_X\Omega^n .
\end{equation}
Here \(\gamma\) is Euler's constant, \(\ddc=(i/2\pi)\partial\bp\), and \(-\Omega\) is positive for \(n>0\).

For a row of vectors \(\boldsymbol x\) write \(Q(\boldsymbol x)=(B(x_i,x_j)/2)_{ij}\). Given \(T\in\Sym_r(\Q)\), \(\boldsymbol\mu\in D^r\), let \(h=\rk T\) and \(d=r-h\). Saturation of the integral kernel gives \(U\in\GL_r(\Z)\) with
\begin{equation}\label{adapt}
 U^\ttt T U=0_d\oplus S,\qquad
 \boldsymbol\mu U=(\boldsymbol\mu_0,\boldsymbol\eta),\qquad
 \iota_T=(U_1,\ldots,U_d),
\end{equation}
where \(U_i\) are the columns of \(U\) and \(S\) is nonsingular of size \(h\), empty if \(h=0\).

\begin{definition}[Arithmetic degree]\label[definition]{degrees}
For \(T\ge0\) and \(\boldsymbol\mu_0=0\), let \(\cY=\cZ(S,\boldsymbol\eta)\) be the stack of special quasi-endomorphisms with moment \(S\) and cosets \(\boldsymbol\eta\). We write \(Z_S\) for a representative of the corrected class
\[
 \mathcal C(S,\boldsymbol\eta)\in\mathrm{CH}_{d}(\im(\cY\longrightarrow\cX))_{\Q}.
\]
On a regular model this is the derived intersection of the \(h\) special divisors on the summand of moment \(S\) \cite[Definition~5.1.3]{HM}. On the normal model we push forward from a regular alteration and divide by its degree as in \cref{heights}. For the empty block \(Z_S=[\cX]\), \(\cY=\cX\). For \(n=0,\ h=1\) we use the divisor of \cref{CMmodel}. The height of the componentwise closure is
\begin{equation}\label{Hdef}
 \cH_h(S,\boldsymbol\eta)=\hdeg\big(\hc(\overline{\cL})^d\mid\overline{Z_S}\big).
\end{equation}
A vertical component \(\mathcal B\) in characteristic \(p\) contributes \(\deg(c_1(\cL)^d\cap[\mathcal B])\log p\). For a horizontal component \(\mathcal B\) take a proper dominant generically finite map \(\pi:\widetilde{\mathcal B}\to\mathcal B\) from a regular scheme such that the inverse image of the boundary on the complex fibre is a normal crossings divisor. Its contribution is
\begin{equation}\label{alterheight}
 \frac{1}{\deg\pi}\,
 \hdeg\big(\hc(\pi^*\overline{\cL})^d\mid [\widetilde{\mathcal B}]\big)
\end{equation}
with the height pairing of \cite[Definition~7.54]{BKK} and the generic stack degree of \(\pi\). Each term carries its multiplicity in \(\overline{Z_S}\).

The Green current sums over rational tuples of moment \(T\), even when the finite cycle is empty. We use the family \(g^\circ(T,v,\varphi;\rho)\) of Garc\'ia and Sankaran \cite[(4.3.8)--(4.3.9)]{GS}, weighting \(\boldsymbol x\) by \(\varphi(g_f^{-1}\boldsymbol x)\) on the component of \(g_f\). For \(F\in C^\infty(\overline{\cX}(\C))\) set
\begin{equation}\label{defG}
 \langle\go_{T,v}(\varphi),F\rangle
 =\CT_{\rho=0}\int_X F|_X\,g^\circ(T,v,\varphi;\rho).
\end{equation}
The integral is initially taken for \(\Re\rho\) large \cite[(9.3.1)]{CZ}.

For \(d>0\) put
\begin{equation}\label{ellT}
 \ell_T(v)=\log\det(\iota_T^\ttt v^{-1}\iota_T),\qquad
 U^{-1}vU^{-\ttt}=\begin{pmatrix}v_{00}&v_{01}\\v_{01}^\ttt&v_{11}\end{pmatrix}
 \quad\text{in sizes }d+h.
\end{equation}
Thus \(\ell_T(v)=-\log\det(v_{00}-v_{01}v_{11}^{-1}v_{01}^\ttt)\) for \(h>0\) and \(\ell_0(v)=-\log\det v\). With the correction of \cite[Definition~9.6.2 and Remark~9.6.3]{CZ}, the arithmetic degree is
\begin{equation}\label{defdegree}
 \begin{split}
 A(T,v,\varphi_{\boldsymbol\mu})={}&
 \tfrac12\langle\go_{T,v}(\varphi_{\boldsymbol\mu}),1\rangle\\
 &+\cH_h(S,\boldsymbol\eta)+\tfrac12\ell_T(v)\int_{\cY(\C)}\Omega^{d-1}.
 \end{split}
\end{equation}
We omit the second line unless \(T\ge0\) and \(\boldsymbol\mu_0=0\), and the last term also when \(d=0\). We extend \(A\) linearly to \(\C[D^r]\). For the indices and cosets of \cref{converse} only the Green term enters, so \(A\) there is defined on the complex variety.
\end{definition}

At \(T=0\) we obtain
\begin{equation}\label{zerodegree}
 A(0,v,\varphi)=\varphi(0)
 \left(\hdeg\,\hc(\overline{\cL})^{n+1}-\tfrac12\vX\log\det v\right)
 +\tfrac12\langle\go_{0,v}(\varphi),1\rangle ,
\end{equation}
where the self-intersection denotes \eqref{Hdef} on the fundamental cycle. Nonzero isotropic tuples can still contribute to the last term.

We use the normalization of \cite[(4.6)--(4.8), (5.8)]{BZ} and for odd \(n\) the metaplectic cover with its rational splitting \cite[\S5.1]{GS}. At \(s=0\) the finite section is the Weil section \(\lambda_f(\varphi)\) and \(\Phi_k\) is the section of the Gaussian on \(\R^{n+2,0}\) with value one at zero. The real additive character is \(\e\). Standard extension multiplies the section by \(|\det a(g)|_\A^s\) for the Siegel Levi coordinate \(a(g)\). In passing to \(\HH_r\) we evaluate at \(g_\tau=n(u_0)m(v^{1/2})\) and multiply by \((\det v)^{-k/2}\).

The arithmetic volume is the height of the full model. The Green term in \eqref{zerodegree} disappears on taking the constant part of the asymptotic expansion along a ray, leaving only the scalar in the functional equation.

\begin{corollary}[Arithmetic volume]\label[corollary]{volcor}
For every maximal even lattice of signature \((n,2)\) the self-intersection of the dual Petersson line on the compactified model is
\begin{equation}\label{volume}
 \hdeg\,\hc(\overline{\cL})^{n+1}
 =\frac{\vX}{2}\,\frac{m_r'(0)}{m_r(0)},
\end{equation}
where \(m_r(s)\) is the scalar of the standard intertwining operator in \eqref{scatter}.
\end{corollary}

The proof separates the dependence on \(v\) from the height. We first prove that the intersections are well defined on the compactification and determine the asymptotic behavior of the Green current along a ray in \(v\). The coherent Siegel--Weil formula gives the same radial derivative for the Green integral and the Eisenstein coefficient with \(q^T\) removed. At a singular index the two extreme Bruhat cells contribute equally to the constant of integration. The remaining identity depends only on the positive definite block and its discriminant cosets. For the empty block it is \eqref{volume}.

To compare successive ranks, fix the last \(h\) vectors \(\boldsymbol y\) of moment \(S>0\) and vary one further vector. If its projection to their span is \(\boldsymbol y b\) and the perpendicular component has norm \(m\), the moment of the enlarged tuple is
\begin{equation}\label{augT}
 S[m,b]=
 \begin{pmatrix}m+Q_S(b)& b^\ttt S\\ Sb&S\end{pmatrix},
 \qquad Q_S(b)=b^\ttt S b .
\end{equation}
The finite quadratic module in \eqref{Delta} records both the coset of the new vector and its projection modulo integral changes by the fixed vectors. We evaluate a theta integral on the cycle of \(\boldsymbol y\) in two ways. An Eisenstein series on the metaplectic cover of \(\SL_2\) gives the analytic coefficients in \cref{theta}, and restriction of a Borcherds product gives the heights in \cref{geometry}. In dimensions one and two orthogonality to holomorphic forms removes the divergent contributions from the cusps.

For \(h=n\) the differences at positive definite matrices become Fourier coefficients of a holomorphic modular form of weight one. By the semi-global formula they vanish when the unique obstruction to representation occurs at an odd prime away from \(|D|\). At each remaining prime we show that the support of a nonzero form would be perpendicular to a class of nonzero norm. Fourier inversion forces invariance under translation by that class, which changes the exponents modulo \(\Z\). Once the top rank is known, a weakly holomorphic form with prescribed constant term in \cref{relprop} determines each height from those in the next rank.

\section{Heights on the integral model}\label{heights}

For \(0\le h\le r\), a positive definite or empty block \(S\) of size \(h\), and \(\boldsymbol\eta\in D^h\), put
\[
 \cY=\cZ(S,\boldsymbol\eta),\qquad Y=\cY(\C),\qquad d_Y=n-h=d-1 .
\]
A representative of \(\mathcal C(S,\boldsymbol\eta)\) has absolute dimension \(d\). Its horizontal components have complex dimension \(d_Y\), so there are none when \(h=r\). Rational equivalence on the open model need not be preserved by taking closures. We will use the support of the intersection to bound the dimension of every boundary contribution to the height.

\subsection{Special cycles and their closures}

In positive dimension we use the normal model, the Kuga--Satake abelian scheme and the tautological line of \cite[\S6.3, Proposition~6.3.2]{HMP}. The tuple stack is finite unramified over \(\cX\) \cite[Definition~2.2.11]{HM}. Its complex branches are transverse intersections of \(h\) perpendicular divisors, since \(S\) is nonsingular.

On each component we take a regular projective alteration of the compactification and write \(a:\widetilde{\cX}\to\cX\) for its restriction, of generic stack degree \(e_a\). We allow the identity on a regular component. Such alterations, also with normal crossings above the boundary, are obtained from a proper scheme cover \cite[\S2.5]{Gil} by closing a point over the generic point and applying \cite[Theorem~8.2]{dJ}. We include the extension of Dedekind bases in the degree and put \(\widetilde{\cY}=\widetilde{\cX}\times_{\cX}\cY\). The local equations of the individual divisors remain non-zero-divisors on \(\widetilde{\cX}\) by dominance, with conormal line \(\omega\) by \cite[Propositions~6.5.1--6.5.3]{HMP}.

We use rational \'etale \(G\)-theory with the filtration by codimension of the image in \(\widetilde{\cX}\). The alternating class \(\mathfrak z_h(\widetilde{\cX})\) of the derived intersection on the moment summand \(\widetilde{\cY}\) lies in \(F^h\) by \cite[Definition~5.1.3 and Proposition~A.4.4]{HM}, applied one divisor at a time. For \(h=0\) it is \([\mathcal O_{\widetilde{\cX}}]\). We choose a presentation
\begin{equation}\label{repup}
 \mathfrak z_h(\widetilde{\cX})=\sum_{\mathcal B} u_{\mathcal B}[\mathcal O_{\mathcal B}]\pmod{F^{h+1}},\qquad \dim \mathcal B=d .
\end{equation}
Here \(\mathcal B\) runs through integral substacks of \(\widetilde{\cY}\). By \cite[Remarks~A.2.2--A.2.3, Theorem~A.2.7 and (A.13)--(A.14)]{HM}, the leading cycles represent the corrected class after pushforward to the image in \(\widetilde{\cX}\). We define \(\mathcal C(S,\boldsymbol\eta)\) on the image in \(\cX\) by pushing forward the cycle
\begin{equation}\label{support}
 \sum_C n_C[C]=(e_a)^{-1}(a_{\cY})_*\sum_{\mathcal B} u_{\mathcal B}[\mathcal B]\quad\text{on }\cY,
 \qquad a_{\cY}:\widetilde{\cY}\longrightarrow\cY.
\end{equation}

For a further proper generically finite domination \(f:\widetilde{\cX}'\to \widetilde{\cX}\) of regular sources of degree \(e_f\), one has
\[
 (f_{\cY})_*\mathfrak z_h(\widetilde{\cX}')=e_f \mathfrak z_h(\widetilde{\cX})\pmod{F^{h+1}}.
\]
To see this, let \(q:\mathfrak Z\to \widetilde{\cX}\) be the derived fibre product of the finite divisor maps. It has finite Tor-amplitude, and its derived base change to \(\widetilde{\cX}'\) is the corresponding product there, since the individual equations remain regular. We take \(f\) representable, so that properness gives finite cohomological dimension. Derived base change and passage to the classical truncation \cite[Corollary~3.4 and Proposition~3.8]{Kha} identify the pushforward before taking the moment summand with \(q^*[Rf_*\mathcal O_{\widetilde{\cX}'}]\). The same identities hold in rational \'etale \(G\)-theory by \cite[(A.17)--(A.18)]{HM}. The projection onto the open and closed summand is exact. The rank difference \([Rf_*\mathcal O_{\widetilde{\cX}'}]-e_f[\mathcal O_{\widetilde{\cX}}]\) is in \(F^1\), and each of the \(h\) intersections raises the filtration by one.

A regular alteration of a dominating component of the fibre product compares any two choices. Thus the pushed class is independent of \(a\), and on a regular open it agrees with the class defined there. On the generic fibre transversality gives multiplicity one on each branch of \eqref{support}. Integral changes of basis preserve the class by the Koszul comparison in \cite[Proposition~5.4.1, Lemmas~5.4.2--5.4.3 and (5.8)--(5.10)]{HM}. The equations on the regular charts of \(\widetilde{\cX}\) are Cartier, and the first-order obstruction to lifting a sum is the sum of the two obstructions by \cite[Proposition~6.5.1]{HMP}. The comparison therefore identifies the moment summands before proper pushforward.

By transversality, the substacks of dimension \(d+1\) giving rational equivalences on the support are vertical. To compute the height of a principal divisor on such a substack we bound the dimension of its boundary in the minimal compactification. The same bound will have to apply to intersections with one further divisor, when only \(d-1\) powers of the line remain.

Let \(\xi\) denote the map to the Siegel minimal compactification for a polarized Kuga--Satake representation. We take powers of lines when passing to coarse spaces.

\begin{lemma}\label[lemma]{boundary}
A positive power of the canonical extension of \(\omega\) is the pullback by \(\xi\) of an ample line on its image. The image of the boundary has dimension at most one in each fibre. For the closure of \(\cY\) the boundary image has dimension zero or is empty in each fibre if \(h=n-1\), and the closure misses the boundary if \(h\ge n\).
\end{lemma}

\begin{proof}
We work at each prime on a neat auxiliary level away from that prime. We use a primitive self-dual enlargement as in \cite[Proposition~B.2.2]{HM}, enlarged further by copies of \(E_8\) if necessary. Two hyperbolic planes supply orthogonal vectors of norm \(-1\) for the polarization of \cite[\S6.1]{HMP}. Such planes split off successively by rational isotropy in indefinite dimension at least five and self-duality.

With this choice at all primes, the models of \cite[\S\S6.3, 8.1]{HMP} are normalizations for the resulting symplectic embedding. Thus \cite[\S4.1.12, Theorem~5.2.11 and Proposition~5.2.13]{MP} give the contraction and its compatibility with the Siegel minimal compactification. On a common toroidal refinement the filtered Clifford bundle \(\mathcal V_{\rm Cl}\) has Lagrangian \(\operatorname{Fil}^1=z\mathcal V_{\rm Cl}\) by \cite[Proposition~8.1.2 and (8.1.4)]{HMP}. A dual vector \(z'\) with \(zz'+z'z=1\) gives
\[
 \omega\otimes (\mathcal V_{\rm Cl}/\operatorname{Fil}^1)\simeq \operatorname{Fil}^1,\qquad
 (\det \operatorname{Fil}^1)^2\simeq\omega^{\rk \operatorname{Fil}^1},
\]
using the polarization for the second isomorphism. The minimal map descends to full Siegel level by functoriality and the line identity descends after taking norms on the normal base. Separatedness identifies the local maps wherever both are defined. The determinant identity on the generic fibre extends away from finitely many primes, so a common power at the exceptional primes expresses a power of \(\omega\) as the pullback of a power of the ample Siegel Hodge line. The boundary strata are flat by \cite[Theorem~4.1.5]{MP}, \cite[(8.1.1)--(8.1.2)]{HMP}. Their minimal images are contained in the closures of the corresponding generic images. These have fibre dimension at most one, since the pure bases for isotropic lines and planes are points and modular curves.

For the sharper bounds take a trait from the tuple stack to a point of its boundary, allowing finite extension and completion. Let \(b>0\) be the torus rank and \(\ell\) a prime invertible on the trait. On rational Tate homology a logarithm of inertia with nonzero tame parameter has rank \(b\). In the polarized 1-motive of \cite[\S1.2, (1.2.2.1)]{MP} its nonzero block is the valuation pairing times that parameter, and the pairing is nondegenerate by positivity. The level tower places the logarithm in \(\operatorname{Lie}G\), and the \(h\) Tate vectors are fixed. Its projection to the orthogonal Lie algebra is nonzero, since its kernel is central and the logarithm is nilpotent. It therefore gives a nonzero nilpotent on the perpendicular space of dimension \(n+2-h\), impossible for \(h\ge n\).

For \(h=n-1\) the even Clifford algebra of the three-dimensional complement becomes \(M_2\) over an algebraic closure. The nilpotent acts with rank one on each standard summand of the Clifford module. Hence \(b\) is half the homology dimension and the degeneration is totally toric. The minimal image is a cusp of dimension zero, also for traits contained in a special fibre.
\end{proof}

When \(n=0\) a separate description of the integral model is needed. The torus is \(F_{\rm CM}^\times\), where \(F_{\rm CM}=C^0(V)\) is imaginary quadratic, and \(K=\widehat{\mathcal O}^{\,\times}\) for \(\mathcal O=C^0(L)\). This order can be nonmaximal. For example, multiplying the negative norm form on the ring of integers \(\mathcal O_{\rm CM}\) by an inert prime \(p\) preserves maximality of the lattice by anisotropy of the norm modulo \(p\), but gives Clifford order of conductor \(p\). The generic level selects the proper \(\mathcal O\)-ideals.

Let \(B_*=E_8\) with a fixed ordered basis \(\boldsymbol y_*\) of moment \(S_*\), and set
\[
 L^*=L\perp B_*,\qquad V^*=L^*\otimes\Q .
\]
A superscript \(*\) denotes the data for \(L^*\), which is maximal since \(D_{L^*}=D\). We take the locus in the generic fibre of \(\cZ^*(S_*,0)\) where the marked tuple belongs at the finite places to \(K^*\boldsymbol y_*\). Witt extension identifies it with the Shimura variety of the pointwise stabilizer \(\GSpin(V)\). The integral Clifford monomial basis gives \(G(\A_f)\cap K^*=K\). Thus we obtain the torus double quotient of \cite[\S4.2]{AGHMP} at level \(\widehat{\mathcal O}^{\,\times}\) with both orientations and the same stabilizers.

\begin{definition}\label[definition]{CMmodel}
For \(n=0\) let \(\cX\) be the normalization of the closure of this locus in the tuple stack, with the pullback of \(\overline\omega^*\). For \(m>0\) and \(\mu\in D\) we define \(\cZ(m,\mu)\) by pulling back \(\cZ^*(m,\mu)\) and taking the summand perpendicular to the marked tuple. Its multiplicities are the scheme lengths.
\end{definition}

\begin{lemma}\label[lemma]{CMcomparison}
The stack \(\cX\) is a proper regular arithmetic curve, finite and representable over the stack of elliptic curves, and \(\cZ(m,\mu)\) is a vertical Cartier divisor on each branch. When \(\mathcal O=\mathcal O_{\rm CM}\), the model, metrized line and divisors agree with those of \cite[\S\S4.3--4.4]{AGHMP}.
\end{lemma}
\begin{proof}
The normalization is regular of dimension one and proper by \cref{boundary} in dimension eight. A branch of the perpendicular divisor is locally given by one equation, nonzero on the generic fibre since \(V\) is negative definite.

The Clifford monomials of \(B_*\) give a left \(C(L)\)-basis of \(C(L^*)\). The corresponding generic decomposition of the Kuga--Satake scheme
\[
 \cA^*=\cA_0\otimes_{C(L)} C(L^*) ,
\]
extends over the regular curve since homomorphisms of abelian schemes extend over discrete valuation rings. Here \(\cA_0\) is the graded abelian surface of the regular Clifford representation on \(C(L)\). The elliptic curve \(\cA_0^+\) has generic homology locally free of rank one over \(\mathcal O\), hence multiplier order exactly \(\mathcal O\). An automorphism fixing \(\cA_0^+\) fixes \(\cA_0^-\) by the isogeny given by right multiplication by a nonzero vector in \(L\), and so fixes \(\cA^*\). The Kuga--Satake action on stabilizers is faithful by passage to a neat prime-to-characteristic frame level. The resulting representable map to the stack of elliptic curves is proper and quasi-finite, hence finite. This identifies \(\cX\) with the normalization in the specified generic CM stack.

If \(\mathcal O=\mathcal O_{\rm CM}\), this is the regular stack of \cite[Definition~4.3.1]{AGHMP} over \(\Z\), by the same normalization. The comparison of the line and of the perpendicular divisor for odd discriminant is given in \cite[Propositions~4.6.1, 4.6.3--4.6.4]{AGHMP}. For the comparison at \(2\) when it ramifies, we use the integral Clifford action.

Write \(\mathcal E=\cA_0^+\) and take a primitive self-dual enlargement \(L^\sharp\) of \(L^*\). Put \(L^\perp=L^\sharp\cap V^\perp\). The small and enlarged schemes are \(\mathcal E\otimes_{\mathcal O_{\rm CM}} C(L)\) and \(\mathcal E\otimes_{\mathcal O_{\rm CM}}C(L^\sharp)\), by projectivity over \(\mathcal O_{\rm CM}\) and extension from the generic fibre. Extension of grade-shifting right Clifford-linear operators is split by projection to the empty complementary monomial. In this common de Rham bundle the lines of \cite[(4.3)--(4.5), Proposition~4.3.5]{AGHMP} and \cite[\S6.3]{HMP} are saturated with the same generic fibre, hence equal. The metric is \cite[(5.8)]{AGHMP}.

It suffices to check rational specialness on geometric points by \cite[Proposition~6.4.2]{HMP}. In rational Tate and crystalline realizations the CM module has rank one over the quadratic algebra, so the enlarged homology is the regular Clifford module. Expansion in orthogonal monomials identifies the graded commutant of \(L^\perp\) among right-linear operators with left multiplication by \(C(V)\). Its odd part is \(V\). The perpendicular special subspace lies in this odd part and has the same dimension two. The integral crystalline inclusion is saturated, so clearing denominators gives the integral realization. By rigidity the operator on abelian schemes is determined on the empty monomial summand and extended by right linearity. Thus the rational action is the conjugate-linear description in \cite[(4.6)--(4.8)]{AGHMP}.

For \(u\in L^\vee\) lifting \(\mu\), choose \(v'\perp L^*\) with \(u+v'\in L^\sharp\). By \cite[(6.4.9)--(6.4.11)]{HMP} the label requires integrality of the action of \(x+v'\). In \cite[(4.21)]{AGHMP} its value on \(e\otimes1\) is
\[
 (x-\id\otimes u)(e)+e\otimes(u+v').
\]
Subtracting the integral term and projecting onto the \(\mathcal O_{\rm CM}\)-summand \(L\) gives \(x-\id\otimes u\in\operatorname{End}(\mathcal E)\otimes_{\mathcal O_{\rm CM}}L\). Conversely this condition suffices by right multiplication and projectivity of \(C(L^\sharp)\). Multiplication by the different, which sends \(L^\vee\) to \(L\), gives \(x\in\operatorname{End}_{\overline{\mathcal O_{\rm CM}}}(\mathcal E)\otimes_{\mathcal O_{\rm CM}}L^\vee\). These are the two conditions of \cite[\S4.4]{AGHMP} on homomorphisms over the base, identifying the divisor schemes.
\end{proof}

\subsection{The Petersson metric and principal divisors}\label{metricest}

A power of \(\cL\) comes from \(\mathcal O(-1)\) under a projective embedding of the minimal image. We use the induced smooth reference metric, denoted by a subscript \(0\), and the given metric itself in dimension zero. Put \(\Omega_0=c_1(\overline{\cL}_0)\).

\begin{proposition}\label[proposition]{heightind}
The height \eqref{Hdef} exists and is independent of the representative \(Z_S\) and the alterations \(a,\pi\). For an integral substack \(C\) on \(\cY\) let \(H(C)\) mean the height of the componentwise closure of its pushforward, including the generic degree. For a horizontal \(C\) of dimension \(d\) we have
\begin{equation}\label{heightchange}
 H(C)=H_0(C)+\frac12\int_{C(\C)}
 \phi\sum_{j=0}^{d_Y}\Omega^j\Omega_0^{d_Y-j},
 \qquad \phi=\log\frac{\|s\|_{\cL,0}^2}{\|s\|_{\cL}^2}
\end{equation}
where \(s\) is a local frame and \(H_0\) is the reference height. With the multiplicities of \eqref{support} we have
\begin{equation}\label{Hh}
 \cH_h(S,\boldsymbol\eta)=\sum_C n_C H(C),
\end{equation}
independently of the adapted basis in \eqref{adapt} when \(\boldsymbol\mu_0=0\). The height is unchanged on a proper regular modification inducing an isomorphism on the generic fibre, with the pulled back line and special cycles and a compatible compactification.
\end{proposition}
\begin{proof}
The invariant metric is good on the canonical extension by \cite[Theorem~5.3]{Auto}, applied on a neat toroidal cover. Thus \(\phi\) is pre-log-log and \(\partial \phi,\ddc \phi\) have Poincar\'e growth \cite[Proposition~3.2]{FM}. This remains true on smooth toroidal compactifications of the perpendicular domains. Pre-log-log forms pull back under the alterations of \eqref{alterheight} by \cite[Proposition~7.5]{BKK}, so all integrals in \eqref{heightchange} converge. In particular the volumes of \(X\) and \(Y\) are finite and \(0<(-1)^n\vX\).

On a projective alteration \eqref{heightchange} is precisely the change of metric formula \cite[Proposition~6.5]{FM}, with \(\|\cdot\|=\exp(-\phi/2)\|\cdot\|_0\). A power of \(\overline{\cL}_0^\vee\) has a semipositive model metric at finite places and the pullback of the Fubini--Study metric at infinity. Thus the reference height satisfies the projection formula for proper models by \cite[Remark~1.4.14, Theorem~1.5.11 and Proposition~1.5.14]{BPS}. The integral scales by the same generic degree by change of variables off lower dimensional sets. Both degrees include the stabilizer ratio \cite[(A.4)]{HM}, \cite[Lemma~1.3]{Gil}.

This argument also computes the top pairing on a proper regular source. Indeed the smooth term is evaluated with pulled back hyperplane sections, and the terms with zero finite part in \cite[Definition~7.54]{BKK} are integrals of the pulled back forms in \eqref{heightchange}. On a further projective alteration both evaluations are multiplied by its degree. Components with smaller dimensional image give zero by projection for the smooth term and by dimension for the top forms. The same projection formula applies to vertical components. This proves independence of \(\pi\).

A principal divisor giving a change of representative extends on its vertical closure to a divisor of degree zero against \(c_1(\cL)^d\). By \cref{boundary} each added boundary component maps under \(\xi\) to a set of dimension at most one if \(d\ge2\), and there are no such components if \(d\le1\). Hence the boundary contributes zero. This proves \eqref{Hh}. On a compatible proper modification, closure commutes with proper pushforward from the open model. The comparison of supported classes and the same projection formulas give the asserted invariance.

Two adapted bases differ by
\begin{equation}\label{kernelchange}
 U'=U\begin{pmatrix}\gamma_0&\gamma_{01}\\0&\gamma_1\end{pmatrix},
 \qquad \gamma_0\in\GL_d(\Z),\quad \gamma_1\in\GL_h(\Z).
\end{equation}
Thus \(\boldsymbol\mu_0\) changes to \(\boldsymbol\mu_0\gamma_0\). When it vanishes the remaining block changes by \(\gamma_1\), which preserves the supported class and its complex volume. In the CM divisor case this is \(x\mapsto\pm x\). Since \(\iota_T'=\iota_T\gamma_0\) and \(\det\gamma_0=\pm1\), the logarithm in \eqref{ellT} is unchanged.
\end{proof}

The divisor of a rational section on the compactification may have components missing from the closure of its divisor on the open model. To pass between the two height formulas we approximate \(\phi\) by smooth functions constant near the boundary. For a smooth convex \(\chi\) equal to zero below \(-1\) and to the identity above \(1\), put
\[
 \phi_M=M-\chi(M-\phi),\qquad
 \Omega_M=\Omega_0+\ddc\phi_M .
\]
Since \(\phi\to+\infty\) at the boundary, the new metric there is a constant multiple of the reference metric.

\Needspace{3\baselineskip}

\begin{proposition}\label[proposition]{heightprop}
Let \(0\le h\le n\), so \(d\ge1\). For a horizontal component \(C\) of \(\cY\), its heights for \(\phi_M\) converge to \eqref{heightchange}. Let \(\psi\) be a rational section of \(\omega^a\) on the normalization of \(C\). Suppose the interior horizontal components of its divisor are special cycles, and \(\log\|\psi\|^2\) is absolutely integrable against \(|\Omega^{d_Y}|\). Then
\begin{equation}\label{hprincipal}
 H(\divi_C\psi)+a H(C)+\frac12\int_{C(\C)}-\log\|\psi\|^2\,\Omega^{d_Y}=0
\end{equation}
where the divisor is taken on the open model. The formula holds for linear combinations of sections with the integrability assumption on the combined logarithm and the horizontal support assumption on the combined divisor. On a vertical \(C\) the corresponding formula has no integral.
\end{proposition}
\begin{proof}
Let \(\widetilde C\) be the normalization of the reduced closure of the image of \(C\) in the generic finite cover defined by \(C\). This is finite over the closure by excellence, using the product of the branch fields on \'etale charts. It restricts to \(C^\nu\), the normalization of \(C\), and retains the generic stack degree. On \(\widetilde C\) the smooth height formula for the full divisor is \eqref{hprincipal}, by \cite[Proposition~6.3, H2--H3]{FM} on a projective alteration, with the projection formula above and \(\omega^a=\cL^{-a}\). For vertical \(C\), \cref{boundary} gives a minimal boundary image of dimension less than \(d_Y\) for \(d_Y\ge1\) and an empty boundary for \(d_Y=0\). Thus every boundary term vanishes against \(c_1(\cL)^{d_Y}\).

For horizontal \(C\) we may compute on a smooth toroidal compactification of a neat cover of its perpendicular domain and divide by the degree. After refinement the map extends by \cite[Proposition~4.1.13]{MP}, pulls back the canonical extension to the canonical extension, and factors through \(\widetilde C(\C)\) by normality. Every boundary prime downstairs is dominated by one upstairs, with orders multiplied by ramification indices.

In local coordinates \(q_i,z_j\) with boundary \(\prod_i q_i=0\), let \(t_i=-\log|q_i|\ge1\). In the coframe \(dq_i/(q_i t_i),dz_j\), the curvatures are uniformly bounded by the chain rule and \(|\phi_M|\ll1+\sum_i\log t_i\). Hence the corresponding heights converge to \eqref{heightchange} on \(C\) and on each interior horizontal divisor by dominated convergence, also after pullback. It remains to justify this limit for a logarithm containing a term proportional to \(t_i\).

Write \(dV_{\rm P}=\prod_i t_i^{-2}dt_i\,d\arg q_i\prod_j d\Re z_j\,d\Im z_j\). If the minimal image of \(q_i=0\) has complex dimension \(b_i<d_Y-1\), we claim that
\begin{equation}\label{tangential}
 |\Omega_M^{d_Y}|\ll\min\{1,\Pi_i/t_i\}\,dV_{\rm P},\qquad
 \Pi_i=(1+\textstyle\sum_{j\ne i}t_j)^{N_0}
\end{equation}
for some \(N_0>0\). In the tube domain realization, the squared norm of the section \(e'+Z-Q(Z)e\) of \(\omega\) is proportional to
\[
 -B(y_*+\textstyle\sum_j t_j v_j,y_*+\textstyle\sum_j t_j v_j),
\]
where \(y_*\) is bounded and all \(v_j\) belong to one closed Lorentz cone. If \(t_i\) exceeds a sufficiently large polynomial in the other \(t_j\), division by the leading power of \(t_i\) gives, with two derivatives in the indicated coframe,
\[
 \phi=a_i\log t_i+\phi_i+O(\Pi_i/t_i).
\]
For an interior ray \(a_i=2\) and the leading coefficient is constant. For a null ray \(a_i=1\) and the coefficient is a positive multiple of the imaginary part of the variable in the upper half-plane on the modular curve, from pairing with \(v_i\). The Siegel domain at a plane cusp gives the same linear expression away from its ends.

The restriction of the reference metric comes from the minimal image. In the Fourier expansion in \(Z\), only the constant term survives on an interior ray, and on a null ray the surviving indices of the dual cone are multiples of that ray. Equivalently, the constant Fourier--Jacobi coefficient is constant along the compact abelian fibres. Thus \(\phi_i\) depends only on the minimal image. The leading terms in \(\Omega_M\), including the term in \(\chi''\partial\phi\wedge\bp\phi\), involve at most \(1+b_i\) complex directions, so their top power vanishes. The uniform bound in the complementary region gives \eqref{tangential} on increasing \(N_0\). Integrating the bound against \(t_i\) in that variable gives \(O(1+\log\Pi_i)\).

If \(b_i=d_Y-1\), the boundary component lies over a cusp of a curve or a modular curve in the boundary of a surface. At a general point the same metric formulas give invariant volume comparable to \(dt_i\,d\arg q_i/t_i^2\) times a smooth positive tangential volume. Absolute integrability forces the combined order there to vanish. After extracting all boundary monomials the remaining holomorphic factors \(\psi_0\) have locally integrable logarithm against \(dV_{\rm P}\). Indeed, rescale to \(|\psi_0|\le1\) and apply Jensen first in \(q_i\), where \(\psi_0|_{q_i=0}\not\equiv0\), then to successive lowest coefficients in the other variables. After integration in the angles and \(z_j\), the bound is \(O(1+\min_i\sum_{j\ne i}t_j)\), integrable since the region with two heights above \(t_*\) has measure \(O(t_*^{-2})\).

Finally the boundary divisors with \(b_i<d_Y-1\) have zero truncated height by projection, as the metric there descends and the arithmetic image has dimension at most \(b_i+1<d_Y\). The vertical boundary terms vanish as above. Passing to the limit in the smooth formula, after combining the logarithms, proves \eqref{hprincipal}.
\end{proof}

\section{The Green integral on the compactification}\label{green}

If \(T\) is singular and positive semidefinite, a tuple in the Green current can map \(\ker T\) to a nonzero isotropic space. Such tuples contribute to the finite part but have zero residue. To see the cancellation at a cusp we must sum at fixed moment before estimating the absolute value.

\Needspace{4\baselineskip}
\begin{definition}\label[definition]{transgression}
For \(x\in V(\R)\), let \(x_z\) be its projection to the oriented negative plane corresponding to \(z\in\cD\). In the metric \(-B(z,\bar z)/2\) on the tautological line put
\[
 \radz(x,z)=-2\pi B(x_z,x_z)=\frac{4\pi|B(z,x)|^2}{-B(z,\bar z)},\qquad
 s_x(z)=\sqrt{2\pi}B(z,x),\qquad
 P_x=\frac{i}{2\pi}\langle D's_x,\overline{D's_x}\rangle .
\]
Thus \(|s_x|^2=\radz(x,z)\) and the Chern connection \(D'\) is unchanged by the constant in \eqref{metric}. For \(\boldsymbol p\in V(\R)^r\) and \(t>0\) the transgression form with its Fourier exponential removed is, by \cite[(2.3.1)--(2.3.5), Propositions~2.4.4--2.4.5]{GS},
\begin{equation}\label{nu}
 \nu_t(\boldsymbol p)=\nu^\circ(\sqrt t\,\boldsymbol p)_{[2r-2]}
 =e^{-t\sum_j\radz(p_j,z)}
   \sum_{i=1}^r\prod_{j\ne i}(\Omega+tP_{p_j}).
\end{equation}
For \(v=\alpha\alpha^\ttt\) and a component indexed by \(g_f\), define
\[
 N_t(T,v,\boldsymbol\mu)=
 \sum_{\substack{\boldsymbol x\in V^r\\Q(\boldsymbol x)=T}}
 \varphi_{\boldsymbol\mu}(g_f^{-1}\boldsymbol x)\,\nu_t(\boldsymbol x\alpha).
\]
\end{definition}
Right orthogonal invariance of \(\nu_t\) makes the sum independent of \(\alpha\). Reindexing and replacing \(\alpha\) by \(U^{-1}\alpha\) give invariance under \((T,v,\boldsymbol\mu)\mapsto(U^\ttt TU,U^{-1}vU^{-\ttt},\boldsymbol\mu U)\). Locally on \(X\), \cite[(4.3.8)--(4.3.9)]{GS} give
\begin{equation}\label{localgreen}
 g^\circ(T,v,\varphi_{\boldsymbol\mu};\rho)=
 \int_1^\infty N_t(T,v,\boldsymbol\mu)t^{-\rho}\,\frac{dt}{t}.
\end{equation}
For \(\Re\rho>n\) this is an identity of densities. On compact sets the fixed moment and bounded negative projections leave finitely many tuples, and the remaining Gaussian tail decreases exponentially in \(t\).

For smooth \(F\) on the compactification set
\[
 I_{T,\boldsymbol\mu}(F)=
 \begin{cases}
 \displaystyle\int_{\cY(\C)}F|_{\cY(\C)}\,\Omega^{d-1},
      &T\ge0,\ d>0,\ \boldsymbol\mu_0=0,\\[3pt]
 0,&\text{otherwise}.
 \end{cases}
\]
We suppress the label in \(I_T\) when it is fixed.

\Needspace{3\baselineskip}

\begin{proposition}\label[proposition]{current}
For each \(T,v,\boldsymbol\mu\) one has \(\sup_{t\ge1}\|N_t\|_{L^1(X)}<\infty\) and, for some \(\epsilon>0\),
\begin{equation}\label{currlimit}
 \int_X F N_t=d\, I_T(F)+O\big(t^{-\epsilon}\|F\|_{C^1}\big)
 \qquad (t\longrightarrow\infty)
\end{equation}
for all smooth \(F\) on \(\overline{\cX}(\C)\). For \(T\ge0\) the sum of terms with \(\boldsymbol x\iota_T\ne0\), with \(\iota_T\) as in \eqref{adapt}, tends to zero in \(L^1\) at a power rate.
\end{proposition}
\begin{proof}
In dimension zero the assertion follows by negative definiteness. For \(n>0\) we apply the two estimates in the proof of \cite[Lemma~11.1, (11.6)--(11.7)]{Gu} to the sum at a cusp and the integral normal to \(Y\), respectively.

Let \(\sigma(z)\) be the lesser of one and the shortest nonzero length in \(V\cap g_f\widehat L\) for the majorant \(B_z(x,x)=B(x,x)-2B(x_z,x_z)\). A sufficiently short lattice vector is isotropic. Poisson summation along its line as in \cite[(9.4)--(9.5)]{Gu} uses only the real signature and translation by that vector. Indeed on the orthogonal complement of the line these translations preserve the moment and every coset. In complex tangent coordinates based on an orthonormal frame of the positive space, with \(x_+\) the positive projection,
\begin{equation}\label{frmmetric}
 \Omega=-\frac{i}{4\pi}\sum_j dz_j\wedge d\bar z_j,\qquad
 P_x=i\sum_{j,l}x_{+,j}x_{+,l}\,dz_j\wedge d\bar z_l .
\end{equation}
In a frame adapted to the line, the Gaussian second moment \(1/(4\pi)\) cancels the corresponding direction of \(\Omega\) in each two-form. Thus the zero frequency wedges \(n\) forms in \(n-1\) complex directions, also for \(n=1\). With the scalar Gaussian restored this proves rapid decrease of the full theta kernel at fixed parameter, including invariant derivatives.

In the coordinates of \eqref{adapt} write \(\boldsymbol x=(\boldsymbol u,\boldsymbol y)\) and \(\radz(\boldsymbol y,z)=\sum_j\radz(y_j,z)\). For \(T\ge0\) the bound of \cite[(11.6)]{Gu}, in invariant norm, is
\[
 |N_t|\ll t^h e^{-c/(t\sigma(z)^2)}
                \sum_{\boldsymbol y}e^{-ct\radz(\boldsymbol y,z)} .
\]
The sum is over \(\boldsymbol y\) of moment \(S\) and label \(\boldsymbol\eta\). For the part with \(\boldsymbol u\ne0\) the exponential outside the sum can be replaced by \(e^{-ct\sigma(z)^2}\). The fixed denominator bound comes from \(L^\vee\), and the Poisson sum uses the translation lattice \(V\cap g_f\widehat L\). The direct Gaussian bound applies when \(\sqrt t\,\sigma\ge1\). In the other range the nonzero dual frequencies absorb any power of \((\sqrt t\,\sigma)^{-1}\), and one subtracts the \(\boldsymbol u=0\) terms only after summing. A negative direction in \(T\) gives exponential decay by the same bound with the fixed positive lower bound on \(\sum\radz(x_j,z)\), as in \cite[(11.8)]{Gu}.

If \(h>n\) there is no positive definite tuple in \(V\). For \(h\le n\) we unfold the finitely many orbits of \(\boldsymbol y\) over \(Y\). In the normal matrix coordinate \(D_0\in\operatorname{Mat}_{h,2}(\R)\) of \cite[(11.7)]{Gu}, \(\radz(\boldsymbol y,z)\asymp |D_0|^2\), and the Jacobian and the ratio of shortest lengths at the plane and its projection \(z_0\) are bounded in both directions by powers of \(1+|D_0|\). Thus normal integration cancels \(t^h\). On \(Y\), \(\sigma(z_0)^{-\delta}\) is integrable for small \(\delta>0\). In dimension \(j=n-h>0\) write \(\varrho_1\) for the largest dilation of an isotropic line in a Siegel set and \(\varrho_2\) for the second dilation in rational rank two. Up to the bounded coordinates the invariant measure is
\begin{equation}\label{siegelmeasure}
 \varrho_1^{-j}d^\times \varrho_1,\qquad\text{or}\qquad
 \varrho_1^{-j}\varrho_2^{-(j-2)}d^\times \varrho_1\,d^\times \varrho_2,\quad \varrho_1\gg \varrho_2\gg1,
\end{equation}
and \(\sigma^{-1}\) grows at most polynomially in \(\varrho_1\). For \(j=0\) the integral is a finite sum. We obtain the uniform bound and, using \(e^{-ct\sigma^2}\ll t^{-\delta/2}\sigma^{-\delta}\), the decay for \(\boldsymbol u\ne0\).

For \(\boldsymbol u=0\) one needs \(\boldsymbol\mu_0=0\) and \(h\le n\). We may take \(\alpha\) upper triangular in the adapted basis, so the first \(d\) columns of \(\boldsymbol x\alpha\) vanish. After the rescaling \(D_0\mapsto t^{-1/2}D_0\) each complex normal Gaussian has mass one. The leading term in \eqref{nu} omits one of the \(d\) zero columns, giving \(d\,I_T\) as in \cite[Proposition~2.6.6(v)]{GS}. Homogeneity makes the integrated Taylor error \(O(t^{-1/2})\) uniform along the cycle for \(F=1\). For general \(F\), its invariant gradient is \(O(\|F\|_{C^1}\sigma^{-a})\) for some \(a\). In the tube domain coordinates of \cref{metricest} the inverse metric in logarithmic coordinates grows polynomially in the heights. On a smaller chart the Lorentz formula bounds each height by a constant times the squared frame norm. For a primitive cusp vector \(e\) and the frame \(z\) with \(B(e,z)=1\), we have \(\sigma^2\le B_z(e,e)=4/(-B(z,\bar z))\). Hence the heights are \(O(\sigma^{-2})\). The same argument at a plane cusp uses the linear height coordinate. Interpolation with the supremum norm therefore bounds the normal variation for \(|D_0|\le1\) by
\[
 C\|F\|_{C^1}\sigma(z_0)^{-a\beta}|D_0|^\beta
 \qquad(0<\beta<1).
\]
Taking \(a\beta<\delta\) gives \(O(t^{-\beta/2})\) after integration. The zero tuple for \(h=0\) gives \(r\Omega^n\) exactly.
\end{proof}

\begin{corollary}\label[corollary]{pairing}
The prescription \eqref{defG} gives a current on \(\overline{\cX}(\C)\). For each basis function, its defining meromorphic family has residue \(d I_T\) and
\begin{equation}\label{finitepart}
 \langle\go_{T,v}(\varphi_{\boldsymbol\mu}),F\rangle
 =\int_1^\infty\left(\int_X F N_t-d I_T(F)\right)\frac{dt}{t}.
\end{equation}
In particular \eqref{defdegree} is independent of the choices in \cref{degrees}.
\end{corollary}
\begin{proof}
For \(\Re\rho>n\) the uniform \(L^1\) estimate allows Fubini in \eqref{localgreen}. The integral against \(F\) is
\[
 \frac{d I_T(F)}{\rho}
 +\int_1^\infty\left(\int_X F N_t-d I_T(F)\right)t^{-\rho}\frac{dt}{t}.
\]
By \eqref{currlimit} the second term is holomorphic for \(\Re\rho>-\epsilon\), locally bounded by a constant times \(\|F\|_{C^1}\). This proves \eqref{finitepart}. Independence of choices follows from \cref{heightind} and \eqref{kernelchange}.
\end{proof}

\section{Fourier coefficients of the Eisenstein derivative}\label{radial}

The Green integral accounts for the variation of a Fourier coefficient in \(v\). To recover the constant of integration we let \(v\) tend to infinity on a ray. At a singular index two terms of the Bruhat expansion survive, which explains the factor of two between the two cases of \eqref{archanswer} below.

We use subscripts \(p\) on \(V,L,D\) for extension of scalars to \(\Q_p\) or \(\Z_p\). Put \(\sigma_j=k-(j+1)/2=(r-j)/2\) for \(0\le j\le r\). In genus \(1\le j\le r\) let \(\Phi^{(j)}(s)\) denote the standard section at parameter \(\sigma_j+s\), of weight \(k\) with finite part determined by \(\boldsymbol\eta\in D^j\). With \(w_j^{-1}=\left(\begin{smallmatrix}0&-1_j\\1_j&0\end{smallmatrix}\right)\) put
\begin{equation}\label{Wfin}
 W^j_{S,p}(s)=\int_{\Sym_j(\Q_p)}
 \Phi^{(j)}_p(w_j^{-1}n(u_j),s)\psi_p(-\tr(Su_j))\,du_j ,
 \qquad W^j_{S,f}(s)=\prod_{p<\infty}W^j_{S,p}(s).
\end{equation}
Here \(\psi_p\) is the local component of the standard additive character. We use product measure in the independent entries, giving \(\Z_p\) mass one, and Lebesgue measure at infinity. Their product is the self-dual adelic measure. We lift \(w_j^{-1}\) by the product of positive quarter turns at infinity and the corresponding Fourier operators at finite places. In particular \(\arg\det(iv_j)=j\pi/2\) for \(v_j>0\). This agrees with restriction to coordinate subspaces, and the determinant characters for rational changes of basis cancel by the product formula.

In genus \(r\) the standard intertwiner satisfies
\begin{equation}\label{scatter}
 M_r(s)\Phi^{(r)}(s)=m_r(s)\Phi^{(r)}(-s)
\end{equation}
with a scalar independent of the coset. Indeed evaluation at the identity after intertwining is invariant under integral unipotent translations. The diagonal translations force every coset in its support to be isotropic. Since \(L\) is maximal, \(D_p\) is anisotropic for every \(p\), leaving only the zero coset. Compact equivariance and multiplicity one of the real weight line give \eqref{scatter}. Changing the real signature preserves the determinant character and reverses the Hasse invariant. Hence \cite[Proposition~6.1 and Lemma~6.3]{GQT} give regularity at zero and \(m_r(0)=-1\). By the functional equation \(m_r(s)m_r(-s)=1\), so the germ
\[
 \beta(s)=(-m_r(s))^{-1/2},\qquad \beta(0)=1,
 \qquad \beta(s)m_r(s)=-\beta(-s)
\]
makes the Eisenstein series odd without changing its central derivative.

\begin{definition}\label[definition]{Whittaker}
For a positive definite matrix \(S\) of size \(j\ge1\) and \(\boldsymbol\eta\in D^j\), put
\begin{align}
 c_j(S,s)&=
 \frac{i^{-jk}(2\pi)^{jk}\,2^{-j(j-1)/2}\pi^{js/2}}
 {\Gamma_j(k+s/2)}\,(\det S)^{\sigma_j+s/2},
 &\Gamma_j(z)&=\pi^{j(j-1)/4}\prod_{i=0}^{j-1}\Gamma(z-i/2),\label{cj}\\
 a_j(S,\boldsymbol\eta;s)&=\beta(s)c_j(S,s)W^j_{S,f}(s),&
 a_0(s)&=\beta(s).\label{aj}
\end{align}
We take the Whittaker and gamma factors for the empty block to be one and omit the label when clear. A pair \((S,\boldsymbol\eta)\) is \emph{compatible} if
\[
 \tr((S-Q(\boldsymbol\eta))u_j)\in\Z\qquad(u_j\in\Sym_j(\Z)).
\]
This condition is independent of the lifts of the cosets. If it fails, \eqref{Wfin} vanishes by translation.
\end{definition}

\begin{lemma}\label[lemma]{density}
The functions \eqref{aj} are regular at zero. For a nonnegative integer \(l\) the local integral \eqref{Wfin} at \(s=l\), for nonsingular \(S\), is
\begin{equation}\label{padicdensity}
 \gamma_p(V)^j\int_{Q(\boldsymbol y)=S}
 \one_{\boldsymbol\eta+L_p(l)^j}(\boldsymbol y)\,d\nu_S(\boldsymbol y).
\end{equation}
Here \(L_p(l)=L_p\perp\mathbb H_p^l\) adds integral hyperbolic planes to the lattice, \(V_p(l)\) is its rational space, and \(\gamma_p(V)\) is the Fourier scalar of \(w_1^{-1}\) in the Weil representation. The measure \(d\nu_S\) is the quotient of self-dual measure on \(V_p(l)^j\) by the product measure in the coordinates \(Q(y_i),B(y_i,y_j)\), \(i<j\).
\end{lemma}
\begin{proof}
For nonsingular \(S\), \eqref{Wfin} stabilizes on large balls, also at \(2\). On the shell \(\|u_j\|_p=p^b\) we average under \(u_j\mapsto\gamma^\ttt u_j\gamma\) with \(\gamma=1+p^a \gamma_*\), \(\gamma_*\) integral and \(a=\lceil b/2\rceil+c_*\). For fixed sufficiently large \(c_*\) and large \(b\) this fixes the section. The quadratic phase in \(\gamma_*\) is integral and the linear character is nontrivial since \(S\) is invertible. Hence \eqref{Wfin} is a Laurent polynomial in \(p^{-s}\). At \(s=l\) the hyperbolic lattice indicators are spherical with Fourier scalar one. Fourier inversion gives \eqref{padicdensity}, since the moment map is submersive above \(S\).

For \(a=n+2\), \(b=a-j\), put
\[
 \mathfrak h_p(V_0,s)=
 \begin{cases}
 1-\chi_{V_0}(p)p^{-\dim V_0/2-s},&\dim V_0\ \text{even},\\
 1,&\dim V_0\ \text{odd}.
 \end{cases}
\]
Here \(\chi_{V_0}\) is the character of the signed determinant. At almost all primes \(S\) and \(V\) are unimodular. The self-dual case of \cite[Lemmas~3.2.1 and 3.3.2]{LZ}, with source rank \(j\) and target rank \(a+2l\), gives by interpolation
\begin{equation}\label{unram}
 W^j_{S,p}(s)=
 \frac{\mathfrak h_p(V,s)}{\mathfrak h_p(V-S,s)}
 \prod_{\lfloor(b-1)/2\rfloor<i\le\lfloor(a-1)/2\rfloor}
             (1-p^{-2i-2s}),
\end{equation}
where \(V-S\) denotes the formal orthogonal complement. The only possible complementary pole at zero has \(b=2\). The signed determinant is then negative at infinity, so the character is nontrivial. The same observation for \(a=2\) gives a nonzero denominator at \(1\). All other Euler products are regular and nonzero there.
\end{proof}

We write \(E_T^\circ(v,s)=q^{-T} E_T(\tau,s,\lambda_f(\varphi_{\boldsymbol\mu})\otimes\Phi_k)\). A prime on a function of \(s\) denotes differentiation in that variable.

\begin{proposition}\label[proposition]{radform}
For \(S>0\) of size \(h\le n\), including the empty block,
\begin{equation}\label{mass}
 \int_Y\Omega^{n-h}=\vX a_h(S;0).
\end{equation}
For \(T\ge0\), with \eqref{adapt} and the convention of \eqref{defdegree},
\begin{equation}\label{archanswer}
 \frac{\langle\go_{T,v}(\varphi_{\boldsymbol\mu}),1\rangle+\ell_T(v)I_T(1)}{\vX}
 =-(E_T^\circ)'(v,0)+
 \begin{cases}
 2\one_{\boldsymbol\mu_0=0}a_h'(S;0),&h<r,\\
 a_r'(T;0),&h=r .
 \end{cases}
\end{equation}
For a matrix with a negative direction, \(\langle\go_{T,v}(\varphi_{\boldsymbol\mu}),1\rangle=-\vX (E_T^\circ)'(v,0)\).
\end{proposition}
\begin{proof}
We first establish the differential identity
\begin{equation}\label{radialder}
 \int_X N_t(T,v,\boldsymbol\mu)=\vX t\frac{d}{dt}(E_T^\circ)'(tv,0).
\end{equation}
For \(n>0\), restoring the Gaussian and dividing \eqref{nu} by \((-\Omega)^n\) gives the scalar Schwartz function of \cite[(3.4.2), (5.3.6)]{GS}. The coherent Siegel--Weil formula gives twice its theta average for probability measure. In the anisotropic case this is \cite[Theorem~5.1.3]{GS}. In the isotropic case we use \cite[\S\S3.2--3.5 and Theorem~7.3(ii)]{GQT} with orthogonal dimension \(r+1\) and Witt index at most \(\min(n,2)\le r\). The rapid decrease in \cref{current} allows us to move the matching spherical operator at a split good place from the theta kernel to the auxiliary Eisenstein series. The double cosets on the full orthogonal group are invariant under inversion by interchange of hyperbolic pairs. The eigenvalue of the adjoint therefore cancels the regularizing polynomial. The constant residue cancels the normalizing factor, leaving the ordinary integral. This argument also applies to a single rapidly decreasing Fourier coefficient.

The orthogonal and special orthogonal averages agree. At infinity the kernel is invariant under the stabilizer of the unoriented plane. At each finite place, reflection in a lattice vector of unit norm fixes all cosets. Indeed, if \(Q(L_p)\subset p\Z_p\), then \(Q/p\) in at least three variables has a nontrivial zero modulo \(p\) by \cite[Corollary~2.5]{SP}. A primitive lift \(z\) satisfies \(Q(z)\in p^2\Z_p\) and \(B(z,L_p)\subset p\Z_p\), contradicting maximality via \(z/p\). These reflections identify the determinant components. The central quotient from \(G\) preserves probability averages.

By \cite[Lemma~3.4.2 and (5.3.13)--(5.3.15)]{GS} the coherent coefficient with exponential removed is \(2(-1)^{r-1}t\,\partial_t (E_T^\circ)'(tv,0)\). Multiplying its half by the positive volume \((-1)^n\vX\) proves \eqref{radialder} in either parity. In dimension zero the classical weight-one and weight-minus-one series with the same finite section satisfy
\[
 -2iv^2\partial_{\bar\tau}E_1(\tau,s)=(s/2)E_{-1}(\tau,s).
\]
The negative definite binary Gaussian gives the section on the right at zero, with factor \(v\) in classical coordinates. Its value is twice the probability average by \cite[Theorem~7.1]{GQT}. For a represented nonzero norm, unfolding the single special orthogonal orbit gives identical integrals on all determinant components, by reflection fixing the vector locally. The zero vector and the two orientations give the same averages as well. Differentiation in \(s\) and division by \(v\) give \eqref{radialder} at \(tv\).

For the asymptotic calculation write
\begin{equation}\label{winfty}
 W^j_{S,\infty}(v_j,s)=
 (\det v_j)^{s/2} e^{2\pi\tr(Sv_j)}
 \int_{\Sym_j(\R)}\frac{\e(-\tr(Su_j))\,du_j}
 {\det(u_j+iv_j)^k|\det(u_j+iv_j)|^s}.
\end{equation}
For \(S>0\) the limit at \(tv_j\) is \(c_j(S,s)\) of \eqref{cj}, locally uniformly in the parameters. Indeed \cite[(3.3.14)--(3.3.15)]{GS} give \eqref{cj} times their function \(\omega(4\pi t S^{1/2}v_jS^{1/2};k+s/2,s/2)\). Their self-dual trace measure is \(2^{j(j-1)/4}\,du_j\), accounting for the additional factor \(2^{-j(j-1)/4}\) here. Rescaling in (3.3.15) gives limit one in its range of convergence. Choosing the shift \(N\) in \cite[(3.3.24)--(3.3.26)]{GS} for a compact set of parameters gives a locally uniform majorant. Thus the limit is holomorphic in the parameters and equals one everywhere. By the same argument the error and its \(t\,\partial_t\) derivative decay at a power rate, also after parameter derivatives, as in \cite[Proposition~3.3.3]{GS}. For a negative direction the decay is exponential by \cite[Proposition~3.3.4]{GS}.

Suppose \(h<r\), and in \eqref{ellT} write \(v''=v_{11}\), \(v'=v_{00}-v_{01}v_{11}^{-1}v_{01}^\ttt\), with \(v'=U^{-1}vU^{-\ttt}\) for \(h=0\). By \cite[Lemmas~5.2.5--5.2.6, (5.2.63), (5.2.71), (5.2.82)]{GS} the rank \(h\) term of \(\beta(s)E_T^\circ(tv,s)\) is
\[
 \one_{\boldsymbol\mu_0=0}(\det(tv'))^{s/2}
       \beta(s) W^h_{S,f}(s) W^h_{S,\infty}(tv'',s).
\]
Restriction evaluates the first \(d\) finite variables at zero. By \eqref{scatter} and the normalization of \(\beta\), the rank \(r\) term is the negative of this expression at \(-s\). For \(h=0\) these are the section and its intertwining integral, with Whittaker factors one \cite[(5.2.91)--(5.2.97)]{GS}. Every intermediate rank \(h<j<r\) carries the factor
\[
 t^{(r+h-2j)s/2-(j-h)(r-j)/2}.
\]
The other factors are meromorphic scalars independent of \(t\) and a shifted real Whittaker function of size \(h\). Laurent coefficients cost at most powers of \(\log t\) and parameter derivatives, so the intermediate terms still decay at a power rate. Consequently for \(T\ge0\), \(h<r\),
\begin{equation}\label{expansion}
 (E_T^\circ)'(tv,0)=
 \one_{\boldsymbol\mu_0=0}
 \big(2a'_h(S;0)+a_h(S;0)(d\log t+\log\det v')\big)+O(t^{-\epsilon})
\end{equation}
with the same bound for \(t\,\partial_t\) of the error. In full positive rank the single term gives \(a'_r(T;0)+O(t^{-\epsilon})\) by \cite[Lemma~5.2.3]{GS}. For a negative direction every term decays exponentially.

At \(T=0_d\oplus S\), \(\boldsymbol\mu=(0,\boldsymbol\eta)\), \(d>0\), comparing \eqref{currlimit} with the radial derivative of \eqref{expansion} proves \eqref{mass}. Now \eqref{finitepart} and \eqref{radialder} give
\[
 \langle\go_{T,v}(\varphi_{\boldsymbol\mu}),1\rangle
 =\lim_{M\to\infty}\big\{\vX((E_T^\circ)'(Mv,0)-(E_T^\circ)'(v,0))-d I_T(1)\log M\big\}.
\]
The finite term \(\vX a_h(S;0)\log\det v'\) is \(-\ell_T(v)I_T(1)\). This proves \eqref{archanswer} and the assertion for a negative direction.
\end{proof}

\Needspace{4\baselineskip}
\begin{definition}\label[definition]{difference}
For \(0\le j\le r\), \(S\) positive definite of size \(j\) or empty, and \(\boldsymbol\eta\in D^j\), define
\begin{equation}\label{defD}
 \mathcal R_j(S,\boldsymbol\eta)=
 \begin{cases}
 \cH_j(S,\boldsymbol\eta)+\vX\,a'_j(S,\boldsymbol\eta;0),&0\le j<r,\\
 \cH_r(S,\boldsymbol\eta)+(\vX/2)\,a'_r(S,\boldsymbol\eta;0),&j=r .
 \end{cases}
\end{equation}
\end{definition}
Equations \eqref{defdegree}, \eqref{Hh} and \eqref{archanswer} now give
\begin{equation}\label{compareall}
 A(T,v,\varphi_{\boldsymbol\mu})+\tfrac12\vX (E_T^\circ)'(v,0)
 =\begin{cases}
 \mathcal R_h(S,\boldsymbol\eta),& T\ge0,\ \boldsymbol\mu_0=0,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
In particular the difference is independent of \(v\) and invariant under simultaneous integral changes of basis. It vanishes at every incompatible pair. The geometric congruence follows from \cite[Remark~2.2.8]{HM} applied to individual vectors and sums of pairs, with the perpendicular description in dimension zero. The Whittaker congruence follows by translation in \eqref{Wfin}.

\section{Relations between consecutive ranks}\label{rankrelations}

Fix a compatible pair \((S,\boldsymbol\eta)\) of size \(0\le h\le n\), with \(S>0\) or empty. The height \(\cH_h\) involves \(d_Y+1\) powers of the metrized line. Cutting the cycle by one special divisor replaces a single power of that line and produces heights \(\cH_{h+1}\). To compare the corresponding Fourier coefficients, we must distinguish the projections \(b\) in \eqref{augT} even when the resulting norms coincide.

\subsection{The Weil representation and principal parts}

Let \(\mathcal V_S=(\Q^h,Q_S)\) have pairing \(B_S(b,c)=2b^\ttt Sc\). The integral changes of the extra vector \(x\mapsto x+\boldsymbol y c\) act on its label and projection by \((\mu,b)\mapsto(\mu+\boldsymbol\eta c,b+c)\). This action determines the finite quadratic module for the relation.

\begin{definition}\label[definition]{discriminant}
For \((S,\boldsymbol\eta)\) as above let
\begin{equation}\label{Delta}
 \begin{gathered}
 M=\ker(\boldsymbol\eta:\Z^h\to D),\qquad D_M=M^\vee/M,\\
 J=\{(\boldsymbol\eta c,c+M):c\in\Z^h\}\subset D\oplus(-D_M),
 \qquad \Delta=J^\perp/J .
 \end{gathered}
\end{equation}
Compatibility gives \(Q_S(c)\equiv Q(\boldsymbol\eta c)\pmod{\Z}\) on \(\Z^h\). Thus \(M\) is even, \(\Z^h\subset M^\vee\), and \(J\) is isotropic. In particular \(\Delta\) is the discriminant module of the even overlattice of \(L\oplus M(-1)\) defined by \(J\). The empty block gives \(\Delta=D\).

A representative \((\mu,b+M)\) of \(\delta\in\Delta\) satisfies
\[
 B_S(b,c)=B_D(\mu,\boldsymbol\eta c)\pmod\Z\quad(c\in\Z^h),\qquad
 Q_\Delta(\delta)=Q(\mu)-Q_S(b)\pmod\Z,
\]
where \(B_D\) is the discriminant pairing. The first condition is exactly the mixed moment congruence. The second fixes the fractional part of the Schur complement \(m\). Thus the compatible positive definite extensions, modulo the changes of \(x\) above, are
\begin{equation}\label{Xdelta}
 [m,\delta]=(S[m,b],(\mu,\boldsymbol\eta)),
 \qquad m>0,\qquad m\equiv Q_\Delta(\delta)\pmod\Z.
\end{equation}
The quantities \(\cH_{h+1},a_{h+1}\) and \(\mathcal R_{h+1}\) are well defined on \([m,\delta]\). All sums over \(m>0,\delta\) use the congruence in \eqref{Xdelta}.
\end{definition}

The two complementary weights in genus one are
\[
 \kappa=k-h/2=1+d_Y/2,\qquad \lambda=2-\kappa .
\]
Our Weil representation \(\rho_\Delta\) acts on \(e_\delta\) by \(\e(Q_\Delta(\delta))\) under translation and by the finite Fourier transform up to a scalar under inversion. Since \(2\kappa-(n-2-h)=4\), the central symmetry in weights \(\kappa,\kappa-2\) is invariance under \(\delta\mapsto-\delta\). We use the metaplectic group throughout. For a weakly holomorphic form
\[
 f(w)=\sum_{\delta,m}c_f(m,\delta)\e(mw)e_\delta^\vee
 \ \in\ M^!_\lambda(\rho_\Delta^\vee),\qquad w=x+iy\in\HH_1 ,
\]
we denote its constant vector by \(c_f(0)\). Pairings between dual representations are bilinear.

\begin{definition}\label[definition]{forms}
Let \(\mathcal M_{\lambda,\Delta}\) consist of the forms \(f\in M^!_\lambda(\rho_\Delta^\vee)\) for which \(c_f(0)=c_0 e_0^\vee\), \(c_0\in\C\). For \(d_Y=1,2\) we also require
\begin{equation}\label{orth}
 (f,g)=\lim_{y_0\to\infty}\int_{\cF_{y_0}}
 \langle f(w),\overline{g(w)}\rangle y^\lambda\, d\mu(w)=0
 \qquad(g\in M_\lambda(\rho_\Delta^\vee)),
\end{equation}
where \(d\mu=dx\,dy/y^2\), \(\cF_{y_0}\) is the standard fundamental domain cut off at height \(y_0\), and conjugation uses the orthonormal basis. The limit exists by integration first in \(x\) above height one and \(\lambda<1\).
\end{definition}

\Needspace{3\baselineskip}

\begin{proposition}\label[proposition]{relprop}
For every \(f\in\mathcal M_{\lambda,\Delta}\) we have
\begin{equation}\label{relation}
 \sum_{\delta,m>0}c_f(-m,\delta)\mathcal R_{h+1}([m,\delta])
       +c_0 \mathcal R_h(S,\boldsymbol\eta)=0 .
\end{equation}
\end{proposition}

To prove \cref{relprop}, we evaluate a single theta integral in two ways. The Eisenstein series in genus one gives the derivatives \(a'_j\) in \eqref{defD}, and the restriction of a Borcherds product gives the two heights. For \(h=n\) the relations with \(c_0=0\) imply modularity in weight one. The relations with \(c_0=1\) then determine the lower ranks successively.

\begin{lemma}\label[lemma]{principal}
For each \(0\le h\le n\) there is a form \(f\in\mathcal M_{\lambda,\Delta}\) with \(c_0=1\). Suppose that the numbers \(b^+(m,\delta)\) on the positive indices are symmetric under \(\delta\mapsto-\delta\) and
\[
 \sum_{\delta,m>0} c_f(-m,\delta)b^+(m,\delta)=0
\]
for every \(f\in M^!_\lambda(\rho_\Delta^\vee)\) with \(c_f(0)=0\), where \eqref{orth} is not imposed. Then the numbers \(b^+(m,\delta)\) are the positive Fourier coefficients of a holomorphic modular form of weight \(\kappa\) and representation \(\rho_\Delta\).
\end{lemma}

\begin{proof}
For a formal series \(\mathfrak f\) of type \(\rho_\Delta\) satisfying the translation and central symmetries and having finite principal part, Borcherds' criterion \cite[Theorem~3.1]{Bor}, in the form \cite[Theorem~2.3]{ES}, gives
\begin{equation}\label{residue}
 \mathfrak f\in M^!_\kappa(\rho_\Delta)
 \quad\Longleftrightarrow\quad
 \CT\langle f,\mathfrak f\rangle=0
 \quad\big(f\in M^!_\lambda(\rho_\Delta^\vee)\big).
\end{equation}
Indeed, for a nonnegative series this is the dual of the exact sequence there, which includes the constant term. Multiplying by a power of the modular discriminant reduces the general case to this one, with the same power multiplying the dual forms of complementary weight.

The map \(f\mapsto c_f(0)\) is onto the allowed constant vectors. An annihilator would give a constant modular form of positive weight \(\kappa\) by \eqref{residue}. Likewise the functional defined by the \(b^+(m,\delta)\) factors through \(c_f(0)\), so a choice of constant coefficient cancels it. This proves the assertion about \(b^+\).

For \(\lambda=0,1/2\) it remains to arrange \eqref{orth}. By finite-dimensional duality it suffices to show that if \((f,g)=\langle c_f(0),a\rangle\) for all \(f\), then \(a=0\) in the allowed constant space. We use the operators \(L_j=-2iy^2\partial_{\bar w}\), \(R_j=2i\partial_w+j/y\) and \(\xi_j H=y^{j-2}\overline{L_j H}\). By surjectivity of \(\xi_\kappa\) \cite[Proposition~3.2 and Theorem~3.7]{BF}, there is a harmonic weak Maass form \(\Psi_g\) with \(L_\kappa \Psi_g=y^\lambda\bar g\). A second solution is
\[
 \Psi^-(x+iy)=-\frac12\int_y^\infty
       ((y+t)/2)^{-\kappa}\overline{g(x+it)}\,dt
\]
by differentiation. Thus \(\mathfrak f=\Psi_g-\Psi^-\) is holomorphic with finite principal part. Stokes' theorem gives \((f,g)=\CT\langle f,\mathfrak f\rangle\), since the constant term of \(\Psi^-\) tends to zero and its negative modes pair with decaying positive modes. By \eqref{residue}, \(\mathfrak f-a\) is modular, hence so is \(a+\Psi^-\). As \(y\downarrow0\), the bound \(g(it)=O(t^{-\lambda})\) for \(t\le1\) gives \(\Psi^-(iy)=O(y^{-1})\), whereas \(\Psi^-(i/y)=O(y^{\kappa-1})\). Inversion now forces \(a=0\) since \(\kappa>1\).
\end{proof}

\subsection{Eisenstein series in genus one}

To relate \(a_{h+1}([m,\delta];s)\) to \(a_h(S;s)\) we disintegrate the density in \eqref{padicdensity} over the last \(h\) vectors. The norm of the remaining perpendicular vector then gives a one-variable Whittaker integral.

For \(l\in\Z_{\ge0}\) and \(Q(\boldsymbol y)=S\) in \(V_p(l)\), put \(V_{\boldsymbol y}^\perp=\langle y_1,\ldots,y_h\rangle^\perp\subset V_p(l)\).

\begin{definition}\label[definition]{sections}
For a representative \((\mu,b+M_p)\) of the local label \(\delta\) define
\begin{equation}\label{condphi}
 \varphi_{\boldsymbol y,\delta}(x_\perp)
   =\one_{\mu+L_p(l)}(\boldsymbol y b+x_\perp),
 \qquad x_\perp\in V_{\boldsymbol y}^\perp.
\end{equation}
The corresponding section on the metaplectic cover of \(\SL_2(\Q_p)\) is
\begin{equation}\label{section}
 \Phi^S_{p,\delta}(g_p,l)=\gamma_p(V)^h
 \int_{Q(\boldsymbol y)=S}\one_{\boldsymbol\eta+L_p(l)^h}(\boldsymbol y)
  \big(\omega_{V_{\boldsymbol y}^\perp}(g_p)\varphi_{\boldsymbol y,\delta}\big)(0)
 \,d\nu_S(\boldsymbol y).
\end{equation}
Here \(\omega_{V_{\boldsymbol y}^\perp}\) is the Weil representation.
\end{definition}
The inducing character is that of \(V\perp(-\mathcal V_S)\) with \(h\) formal hyperbolic planes removed. It is determined by the signed determinant of this quadratic space, independently of a global embedding of \(\mathcal V_S\).

\begin{lemma}\label[lemma]{localcond}
The sections \eqref{section} continue to parameter \(s+d_Y/2\), with values \(\Phi^S_{p,\delta}(g_p,s)\) Laurent polynomial in \(p^{-s}\) on the compact group. Their tensor product has the finite transformation law for \(\Delta\), and \(\Phi^S_{p,0}(1,s)=W^h_{S,p}(s)\). For \(m\ge0\),
\begin{equation}\label{condW}
 W^{h+1}_{S[m,b],p}(s)=
 \gamma_p(\mathcal V_S)|\det(2S)|_p^{-1/2}
 \int_{\Q_p} \Phi^S_{p,\delta}(w_1^{-1}n(t),s)\psi_p(-mt)\,dt .
\end{equation}
\end{lemma}
\begin{proof}
The compact action follows from the finite-index inclusion
\(\boldsymbol y M_p\perp\Lambda_p\subset L_p(l)\), with
\(\Lambda_p=L_p(l)\cap V_{\boldsymbol y}^\perp\). The calculation with discriminant forms following \cite[(4.6)]{Gu} applies to this inclusion. In the lift of \(e_\mu\) to the smaller lattice, extraction of the \(b+M_p\) coordinate gives precisely \(\varphi_{\boldsymbol y,\delta}\) on \(D_{\Lambda_p}\). The matrix so obtained vanishes outside \(J_p^\perp\) and is constant along \(J_p\). It therefore intertwines the action on \(\Delta_p\) with that on Schwartz functions on \(V_{\boldsymbol y}^\perp\), including for a nonprimitive embedding. Right translation of the vector in \eqref{section} acts by the transpose of the matrix acting on Schwartz functions. The opposite additive characters at the finite places and infinity give the sign in the translation law of \(\rho_\Delta\). Adding self-dual hyperbolic planes preserves the compact action.

At \(g_p=1\) the extra condition is \(\boldsymbol y b\in\mu+L_p(l)\). Let \(\gamma_b\) be a basis matrix of \(\Z_p^h+\Z_p b\). If the labels \(\boldsymbol\eta,\mu\) extend to this lattice, write \(\boldsymbol\eta_{\gamma_b}\) for the label of \(\boldsymbol y \gamma_b\). The tuple and moment measures scale by \(|\det \gamma_b|_p^{n+2+2l}\) and \(|\det \gamma_b|_p^{h+1}\), respectively. Hence at \(s=l\),
\begin{equation}\label{extendlabel}
 \Phi^S_{p,\delta}(1,s)=|\det \gamma_b|_p^{-2\sigma_h-2s}
 W^h_{\gamma_b^\ttt S\gamma_b,p}(s;\boldsymbol\eta_{\gamma_b}).
\end{equation}
If the labels are inconsistent the value is zero. For \(\delta=0\) we take \(b=0\) and \(\gamma_b=1_h\). The Laurent polynomial assertion follows from \cref{density}, first at the identity and then on the compact group by equivariance. The inducing law extends the section to the group.

At \(s=l\) sufficiently large, we disintegrate \eqref{padicdensity} using \(x=\boldsymbol y b'+x_\perp\). The self-dual measure of \(x\) is \(|\det(2S)|_p^{1/2}db'\,dx_\perp\). Fixing the mixed moments \(2Sb'\) contributes \(|\det(2S)|_p^{-1}\), leaving the norm equation \(Q(x_\perp)=m\). The ratio of Fourier scalars is \(\gamma_p(V)/\gamma_p(V_{\boldsymbol y}^\perp)=\gamma_p(\mathcal V_S)\). For \(m=0\) one first truncates the Fourier variable of the norm to a ball. Inversion in the remaining coordinates is at a submersion since \(S\) is nonsingular. Absolute convergence of the intertwining integral for large \(l\) permits removal of the truncation. Both sides of \eqref{condW} have convergent Laurent expansions in \(p^{-s}\) near zero with finite principal part by Iwasawa decomposition. Equality at \(p^{-l}\) proves the identity by continuation.
\end{proof}

The sections are spherical almost everywhere with values \(W^h_{S,p}(s)\) at the identity. Their product is regular near zero by \eqref{unram}. With the factor \(\beta(s)c_h(S,s)\) included after continuation, let \(\cE_\kappa(w,s)\) and \(\cE_{\kappa-2}(w,s)\) be the resulting Eisenstein series on \(\HH_1\) in the indicated weights. In classical coordinates we sum the translates of \(y^{s/2}\mathbf b(s)\) and \(y^{1+s/2}\mathbf b(s)\), respectively, over the upper triangular cosets with the slash action of type \(\rho_\Delta\), where
\[
 \mathbf b_\delta(s)=\beta(s)c_h(S,s)\prod_p \Phi^S_{p,\delta_p}(1,s),\qquad \mathbf b_0(s)=a_h(S;s).
\]
For \(\gamma_b\) a basis matrix of \(\Z^h+\Z b\), the product formula in \eqref{extendlabel} and \eqref{cj} give
\begin{equation}\label{bextend}
 \mathbf b_\delta(s)=|\det \gamma_b|_\infty^s\,a_h(\gamma_b^\ttt S \gamma_b,\boldsymbol\eta_{\gamma_b};s)
\end{equation}
when the labels extend, and zero otherwise.

The following consequence of the harmonic Maass form criterion applies both to a possible residue of \(\cE_\kappa\) and to the difference in \eqref{RG}.

\begin{lemma}\label[lemma]{harmonic}
Let \(\Psi\) be a smooth modular form of weight \(\kappa>1\) and type \(\rho_\Delta\) of polynomial growth, with \(R_{\kappa-2}L_\kappa \Psi=0\). If its constant term tends to zero, then \(\Psi\) is a holomorphic cusp form.
\end{lemma}
\begin{proof}
By \cite[(3.2)--(3.3) and Proposition~3.2]{BF}, \(\Psi=O(y^{1-\kappa})\) and \(g=\xi_\kappa\Psi\) is holomorphic at the cusp. Since \(\lambda=2-\kappa<1\), its Petersson norm converges. Stokes' theorem as in the proof of \cite[Proposition~3.5]{BF} gives
\[
 \|g\|_\lambda^2=\lim_{y_0\to\infty}
 \int_{-1/2}^{1/2}\langle g(x+iy_0),\Psi(x+iy_0)\rangle\,dx=0 .
\]
Thus \(L_\kappa \Psi=0\).
\end{proof}

\begin{proposition}\label[proposition]{genusone}
The family \(\cE_\kappa\) is regular at zero. For \(m>0\) its \((m,\delta)\)-coefficient divided by \(\e(mw)\) is independent of \(y\) at \(s=0\) and tends as \(y\to\infty\) to \(a_{h+1}([m,\delta];s)\), also after differentiation in \(s\) at zero. The constant term at \(\delta=0\) is
\begin{equation}\label{constantone}
 \begin{cases}
  y^{s/2}a_h(S;s)+y^{1-\kappa-s/2}\mathbf b^*_0(s),&d_Y>0,\\
  y^{s/2}a_n(S;s)-y^{-s/2}a_n(S;-s),&d_Y=0 ,
 \end{cases}
\end{equation}
with \(\mathbf b^*_0\) regular at zero for \(d_Y>0\).
\end{proposition}
\begin{proof}
Let \(c_{1,\kappa}(m,s)\) denote \eqref{cj} in size one with weight \(\kappa\), using \(i^t=\exp(\pi i t/2)\). The determinant identity \(\det S[m,b]=m\det S\) and the product for \(\Gamma_j\) give
\[
 \frac{c_{h+1}(S[m,b],s)}{c_h(S,s)c_{1,\kappa}(m,s)}
   =i^{-h/2}(\det 2S)^{-1/2}.
\]
The product of the finite scalars in \eqref{condW} is the reciprocal by Weil reciprocity. Thus \eqref{winfty} in genus one gives the positive coefficient by \cite[(3.3.14)--(3.3.15), Proposition~3.3.3]{GS}. In particular the real factor after removing the exponential is constant at zero. Negative frequencies decay exponentially up to powers of \(y\) and \(\log y\), also for Laurent coefficients, by \cite[Proposition~3.3.4]{GS}.

For \(h=n\), the second term of the constant coefficient is determined by the open Bruhat cell in \cref{radform}. For \(S[0,0]=0\oplus S\) and imaginary part \(y\oplus v_h\), the archimedean reduction of \cite[Lemma~5.2.6(ii)]{GS}, in our measure, is
\begin{equation}\label{oppint}
 W^{h+1}_{S[0,0],\infty}(y\oplus v_h,s)=
 y^{1-\kappa-s/2} I_k(s)\pi^{h/2}
 \frac{\Gamma(\kappa+s-1)}{\Gamma(k+s-1)}
 W^h_{S,\infty}(v_h,s-1),
\end{equation}
where
\[
 I_k(s)=\int_\R (x+i)^{-k}|x+i|^{-s}\,dx
  =i^{-k}2^{2-k-s}\pi
       \frac{\Gamma(k+s-1)}{\Gamma(k+s/2)\Gamma(s/2)} .
\]
Indeed for lower block \(\tau_h=u_h+iv_h\) and real mixed column \(t\) the Schur complement has imaginary part \(y+t^\ttt(-\Im \tau_h^{-1})t\). Integration in the first diagonal entry gives \(I_k(s)\) times this quantity to the power \(1-k-s\). The beta integral in \(t\) gives \eqref{oppint} since \(\det(-\Im \tau_h^{-1})=\det v_h/|\det \tau_h|^2\).

As \(v_h\) tends to infinity on a ray, the limit in \cref{radial} applies at \(s-1\). Combining its factor with the finite scalars of \eqref{condW} gives
\[
 I_k(s)\pi^{h/2}\frac{\Gamma(\kappa+s-1)}{\Gamma(k+s-1)}
 c_h(S,s-1)\,i^{h/2}(\det 2S)^{1/2}
 =c_h(S,s)I_\kappa(s).
\]
Thus the second term in the genus-one constant coefficient is the limit of the contribution of the open Bruhat cell with the same normalization \(\beta\). By \eqref{scatter} and \cite[(5.2.82), (5.2.97)]{GS} this is \(-y^{-s/2}a_n(S;-s)\). For \(h=n=0\) this term is the intertwiner itself. These comparisons hold first in a half-plane of convergence and then meromorphically.

The two weights are related by differentiation of their identity terms,
\begin{equation}\label{raising}
 L_\kappa\cE_\kappa=(s/2)\cE_{\kappa-2},\qquad
 R_{\kappa-2}\cE_{\kappa-2}=(\kappa-1+s/2)\cE_\kappa .
\end{equation}
For \(d_Y=0\) both series are regular at zero by \cite[Proposition~6.1]{GQT}, applied to the holomorphic combination of standard sections on \(\Sp_2\). For \(d_Y>0\) the constant term of \(\cE_\kappa\) is \(y^{s/2}\mathbf b(s)+y^{1-\kappa-s/2}\mathbf b^*(s)\). Since \(\mathbf b\) is regular, a leading polar coefficient would be harmonic by \eqref{raising}, with constant term \(O(y^{1-\kappa})\) and exponentially decreasing nonconstant modes.

It would be cuspidal by \cref{harmonic} and orthogonal to all cusp forms by unfolding and continuation, a contradiction. Thus \(\cE_\kappa\) and \(\mathbf b^*\) are regular at zero.
\end{proof}

\section{The theta integral on a special cycle}\label{theta}

For a fixed tuple \(\boldsymbol y\) of moment \(S\), the Gaussian on the real orthogonal complement replaces the local sections in \eqref{section}. Its theta integral over \(Y\) will recover the coefficients of \(\cE_\kappa\).

\begin{definition}\label[definition]{thetakernel}
For \(\delta\) represented by \((\mu,b+M)\), \(w=x+iy\in\HH_1\) and \((z,g_f,\boldsymbol y)\in Y\), set
\begin{align}
 \theta_\delta(w,z)&=\sum_{\substack{x'\in V\cap g_f(\mu+\widehat L)\\
 B(x',y_i)=B_S(b,e_i)}}
 \e(w Q(x_\perp))e^{-y\radz(x_\perp,z)},&
 x_\perp&=x'-\boldsymbol y b,\label{thetaY}\\
 \theta(w,z)&=\sum_\delta\theta_\delta(w,z)e_\delta .\notag
\end{align}
Here \(e_i\) is the \(i\)-th coordinate vector. For \(f\in\mathcal M_{\lambda,\Delta}\), the regularized theta integral is
\begin{equation}\label{I}
 \cI(f)(z)=
 \lim_{y_0\to\infty}
 \left(\int_{\cF_{y_0}}\langle f(w),y\theta(w,z)\rangle\,d\mu(w)-c_0\log y_0\right)
\end{equation}
off the divisors of its principal part.
\end{definition}

The function \(y\theta\) transforms in weight \(\kappa-2\) and type \(\rho_\Delta\) by \cite[(4.6)]{Gu} and the intertwiners of \cref{localcond}. Only \(\delta=0\) contributes to the subtraction in \eqref{I}, since \(c_f(0)=c_0e_0^\vee\).

\begin{proposition}\label[proposition]{analyticrelation}
For every \(f\in\mathcal M_{\lambda,\Delta}\), the function \(\cI(f)\) is absolutely integrable on \(Y\) for the invariant volume and
\begin{equation}\label{analrel}
 \frac{1}{2\vX}\int_Y\cI(f)\Omega^{d_Y}
 =c_0a_h'(S;0)+
 \begin{cases}
 \displaystyle\sum_{\delta,m>0}c_f(-m,\delta)a'_{h+1}([m,\delta];0),&d_Y>0,\\[4pt]
 \displaystyle\frac12\sum_{\delta,m>0}c_f(-m,\delta)a'_r([m,\delta];0),&d_Y=0.
 \end{cases}
\end{equation}
\end{proposition}

The difficulty in interchanging the two integrations comes from the split spaces of signatures \((1,2)\) and \((2,2)\). There the divergent terms in the average of \(y\theta\) vanish under both the pairing with \(f\) and the Maass raising operator. We evaluate the integral after applying this operator and use Stokes' theorem to recover \eqref{analrel}.

On each component of \(Y\) the entries of \(\theta\) are finite sums of theta functions of lattice cosets in the orthogonal complement \(V_{\boldsymbol y}^\perp\) of signature \((d_Y,2)\). At fixed \(w\) the Gaussian sum on a Siegel set is \(O(1+\varrho_1)\) in rational rank one and \(O((1+\varrho_1)(1+\varrho_2))\) in rank two, by summing in the contracted directions. In \eqref{siegelmeasure}, with \(j=d_Y\), these bounds remain integrable after multiplication by a small positive power of \(\varrho_1\) except in the two split cases.

In those cases finite covers of the components are modular curves or products of two modular curves, since the split spin groups are \(\SL_2\) and \(\SL_2\times\SL_2\). We use cusp coordinates \(z_j=\alpha_j+i\upsilon_j\), \(\upsilon_j\ge \upsilon_*>1\). From \(y\theta\) we subtract the following functions, extended by zero off the indicated cusps and added where two cusps meet,
\begin{equation}\label{subtraction}
 \upsilon_1\sqrt y\,\overline{\vartheta(w)}
 \quad(d_Y=1),\qquad
 \upsilon_j\,\mathbf v_j \quad(d_Y=2,\text{ on the }j\text{-th cusp}).
\end{equation}
Here \(\vartheta\) is a vector of unary positive definite theta series with cosets and constant factors, and \(\mathbf v_j\) is a constant vector. We denote their sum by \(\Theta_\partial\) and take \(\Theta_\partial=0\) in the convergent cases.

On the curve a hyperbolic pair and a negative line give lengths comparable to \(\upsilon_1^{-1},1,\upsilon_1\), up to bounded triangular shears. A nonzero coordinate dual to the contracted line gives Gaussian decay in \(\upsilon_1\). When it is zero, Poisson summation on the contracted line gives a zero frequency proportional to \(\upsilon_1/\sqrt y\) times the theta series of the negative line. This gives \eqref{subtraction}, with error \(O(\upsilon_1e^{-c\upsilon_1^2})\) for \(w\) in compact sets.

On the surface we use two-by-two matrices with a multiple of the determinant. The majorant is a squared Euclidean norm after two triangular changes of determinant one. In \(\upsilon_1\ge \upsilon_2\ge1\) the four scales are, up to fixed factors,
\[
 \ell_1=(\upsilon_1\upsilon_2)^{-1/2},\quad \ell_2=(\upsilon_2/\upsilon_1)^{1/2},\quad \ell_2^{-1},\quad \ell_1^{-1}.
\]
We take \(\upsilon_2\asymp1\) on the compact part of the second curve. The first pair spans an isotropic plane. With the last pair zero, the zero Poisson frequency on this plane gives \(\upsilon_1\mathbf v_1\) since \(\ell_1\ell_2=1/\upsilon_1\). A nonzero last pair or a nonzero dual frequency has length \(\gg \ell_2^{-1}\). The sum over the short coordinates is \(O((\ell_1\ell_2)^{-1})\), giving an error \(O(\upsilon_1e^{-c\upsilon_1/\upsilon_2})\). Both this bound and the smaller subtraction \(\upsilon_2\mathbf v_2\) are integrable against \(\prod_j d\alpha_j\,d\upsilon_j/\upsilon_j^2\). The other region is obtained by reversing the indices.

These estimates apply to translates by decomposition into rectangular congruence classes. They hold with invariant derivatives in \(z\) and ordinary derivatives in \(w\), by differentiation of the Gaussians and their Poisson transforms. Each leading term in \eqref{subtraction} is modular in \(w\) by taking the limit with the other variables fixed. It is killed by \(R_{\kappa-2}\) and pairs to zero with \(f\) by \eqref{orth}.

The integral
\[
 \cG(w)=\frac{1}{\vX}\int_Y(y\theta(w,z)-\Theta_\partial(w,z))\Omega^{d_Y}
\]
is smooth in \(w\). For \(y\ge1\) the dual scales are divided by \(\sqrt y\). Up to polynomial factors in \(y\), the two Poisson errors are then bounded by \(\upsilon_1\exp(-c\upsilon_1^2/y)\) and \(\upsilon_1\exp(-c\upsilon_1/(y\upsilon_2))\), respectively. Thus the \(L^1(Y)\) norms of the subtracted kernel and its \(w\)-derivatives grow at most polynomially.

\begin{lemma}\label[lemma]{fubini}
For \(f\in\mathcal M_{\lambda,\Delta}\) the function \(\cI(f)\) is absolutely integrable on \(Y\) and
\begin{equation}\label{fub}
 \frac1{\vX}\int_Y \cI(f)\Omega^{d_Y} =
 \lim_{y_0\to\infty}
 \left(\int_{\cF_{y_0}}\langle f,\cG\rangle\,d\mu
                 -c_0 a_h(S;0)\log y_0\right).
\end{equation}
For \(d_Y>0\) the constant term of \(R_{\kappa-2}\cG\) tends to \((\kappa-1)\) times the integral of the zero-vector terms of \(\theta\), divided by \(\vX\).
\end{lemma}
\begin{proof}
For each \(z\) we may replace \(y\theta\) by \(y\theta-\Theta_\partial\) in \eqref{I}, because the integral against each subtraction vanishes in the limit. On the compact part of the modular domain the preceding estimates give absolute integrability. Above height one we integrate first in \(x\).

Only finitely many positive indices of \(\theta\) pair with the principal part of \(f\). For each such \(m\) the coefficient of \(\theta\) divided by \(\e(mw)\) has \(L^1(Y)\) norm \(O(y^{-1})\). Indeed unfolding the finitely many vector orbits leaves a finite-volume divisor and a Gaussian in two real normal directions as in \cref{current}. The subtractions have no positive frequencies. Negative frequencies pair with the exponentially decreasing positive tail of \(f\), and polynomial growth in \(L^1(Y)\) suffices.

The zero vector gives \(c_0a_h(S;0)\log y_0\) by \eqref{mass}. For the remaining constant term of \(\theta-\Theta_\partial/y\) we need integrability against \(dy/y\) in \(L^1(Y)\). In the convergent cases nonzero isotropic vectors have length \(\gg1/\varrho_1\) on a Siegel set, so the small power of \(\varrho_1\) available above gives \(O(y^{-\epsilon})\) after integration. On a compact part there is a fixed positive lower bound.

On the split curve the sum on the contracted line, excluding zero and subtracting its density, is \(O(\min(1,\upsilon_1/\sqrt y))\). For \(\upsilon_1<\sqrt y\) this follows from the spacing in each translate. For \(\upsilon_1\ge\sqrt y\) the error in comparison with the integral is bounded by the total variation of a Gaussian plus the possible zero term. Other isotropic vectors have an exponentially decreasing integral. The integrated bound is \(O((1+\log y)/\sqrt y)\).

On the split surface in the region \(\upsilon_1\ge \upsilon_2\), the corresponding plane sum is \(O(1/(\ell_1\sqrt y))\). When \(\ell_1\sqrt y\le1\), the error in the first coordinate is \(O(1+1/(\ell_2\sqrt y))\) after summation in the second, and the error in the second is \(O(1/(\ell_1\sqrt y))\). When \(\ell_1\sqrt y>1\), the nonzero terms are exponentially small and the density is \(O(1/(\ell_1\sqrt y))\). Including the terms off the plane and the smaller subtraction gives the bound
\[
 C\left(\sqrt{\upsilon_1\upsilon_2/y}+\upsilon_1e^{-cy\upsilon_1/\upsilon_2}+\upsilon_2/y\right).
\]
Its integral over \(\upsilon_1\ge \upsilon_2\) is \(O(y^{-1/2})\). These comparisons also apply after \(y\partial_y\), which replaces the Gaussian by a polynomial times a Gaussian. This proves \eqref{fub} and the asserted limit for the constant term.
\end{proof}

Applying \(R_{\kappa-2}\) to \(\cG\) removes the subtractions. The resulting integral can be evaluated using the volume identity \eqref{mass}.

\begin{lemma}\label[lemma]{thetaSW}
If \(d_Y>0\), then
\begin{equation}\label{RG}
 R_{\kappa-2}\cG=(\kappa-1)\cE_\kappa(w,0).
\end{equation}
Consequently \(\cG-\FP_{s=0}\cE_{\kappa-2}(w,s)=y^\lambda\overline{g(w)}\) for some \(g\in M_\lambda(\rho_\Delta^\vee)\), which is zero when \(\lambda<0\). If \(d_Y=0\), then \(\cE_{-1}(w,0)=2\cG(w)\).
\end{lemma}

\begin{proof}
Suppose \(d_Y>0\). For \(x_\perp\) as in \eqref{thetaY} write \(m=Q(x_\perp)\), \(\radz'=\radz(x_\perp,z)\) and \(\varphi^{\rm KM}_y(x_\perp)=e^{-y\radz'}(\Omega+yP_{x_\perp})\) on the perpendicular domain. By \eqref{frmmetric},
\begin{equation}\label{traceraise}
 R_{\kappa-2}(y\,\e(mw)e^{-y\radz'})\Omega^{d_Y}
 =\frac{d_Y}{2}\e(mw)\varphi^{\rm KM}_y(x_\perp)\wedge\Omega^{d_Y-1}.
\end{equation}
Indeed after removing \(\e(mw)e^{-y\radz'}\Omega^{d_Y}\) both sides are \(d_Y/2-y(\radz'+4\pi m)\). Applying \(L_\kappa\) and using the transgression identity \cite[Proposition~2.4.5(b)]{GS} gives
\[
 L_\kappa R_{\kappa-2}(y\theta)\,\Omega^{d_Y}
   =-\frac{d_Y}{2}\ddc_z(y\theta)\wedge\Omega^{d_Y-1}.
\]
A second application of \(R_{\kappa-2}\) annihilates the terms of \eqref{subtraction}, leaving a kernel integrable together with its first invariant derivatives. Stokes' theorem with cutoffs tending to one in logarithmic cusp heights and having uniformly bounded invariant gradient therefore makes the integral of the right side zero. Thus \(R_{\kappa-2}L_\kappa(R_{\kappa-2}\cG)=0\).

By \eqref{raising} the difference in \eqref{RG} is harmonic. Its constant term tends to zero in every component. Indeed the zero-vector condition in \eqref{thetaY} is \(\boldsymbol y b\in g_f(\mu+\widehat L)\). When the labels extend, this locus is the complex cycle with block \(\gamma_b^\ttt S\gamma_b\) and label \(\boldsymbol\eta_{\gamma_b}\) of \eqref{bextend}, by the change of basis \(\boldsymbol y\mapsto\boldsymbol y \gamma_b\). Thus its mass divided by \(\vX\) is \(\mathbf b_\delta(0)\) by \eqref{mass} and \eqref{bextend}. Otherwise both vanish. Now \cref{fubini} gives the stated limit for the difference, which is therefore a holomorphic cusp form by \cref{harmonic}.

For \(m>0\) let \(Y_{m,\delta}=\cZ(S[m,b],(\mu,\boldsymbol\eta))(\C)\). By \eqref{traceraise} and the normal integration in \cref{current}, the \((m,\delta)\)-coefficient of \(R_{\kappa-2}\cG\) divided by \(\e(mw)\) tends to
\[
 \frac{d_Y}{2\vX}\int_{Y_{m,\delta}}\Omega^{d_Y-1}
 =(\kappa-1)a_{h+1}([m,\delta];0).
\]
Here the equality follows from \eqref{mass} in size \(h+1\). By \cref{genusone} all positive coefficients of the cusp form vanish, proving \eqref{RG}. The first identity in \eqref{raising} gives at most a simple pole for \(\cE_{\kappa-2}\), and the second identifies the image of its finite part under \(R_{\kappa-2}\) with the right side of \eqref{RG}. In polynomial growth the kernel of this operator consists of \(y^\lambda\) times conjugates of holomorphic forms of weight \(\lambda\).

Now suppose \(d_Y=0\). If there is no embedding with the required labels at some finite place, the local section \eqref{section} vanishes at \(s=0\) on the compact group and \(Y\) is empty. Otherwise the local-global theorem gives a rational embedding \(\boldsymbol y_0\) of \(\mathcal V_S\) into \(V\). Write \(V_{\boldsymbol y_0}^\perp\) for its negative definite binary complement. By Witt's theorem and a reflection on \(V_{\boldsymbol y_0}^\perp\), the embedding space is \(\SO(V)/\SO(V_{\boldsymbol y_0}^\perp)\).

The probability average over \(Y\) is the average over the finite adelic embeddings satisfying the labels of the probability theta integral on \(\SO(V_{\boldsymbol y_0}^\perp)(\Q)\backslash\SO(V_{\boldsymbol y_0}^\perp)(\A)\). Indeed in the uniformization with \(\boldsymbol y_0\) fixed, \(g_f\) ranges over the elements with \(g_f^{-1}\boldsymbol y_0\) in the given cosets. Disintegration along \(\SO(V_{\boldsymbol y_0}^\perp)(\A_f)\) gives the normalized local restrictions of \(d\nu_S\), by invariance of these measures on the smooth orbit. The compact open conditions give finitely many integral orbits locally and one almost everywhere. Both orientations have the same Gaussian, and the center cancels in the probability average.

As in the binary case of \cref{radform}, \cite[Theorem~7.1]{GQT} gives twice this inner average as the weight \(-1\) Eisenstein value for the finite Schwartz function \eqref{condphi}. The total mass divided by \(\vX\) is \(a_n(S;0)\) by \eqref{mass}. Since each local mass before normalization is \(\gamma_p(V)^{-n}W^n_{S,p}(0)\) by \eqref{padicdensity}, multiplication by \(a_n(S;0)\) restores exactly the sections \eqref{section} and the scalar \(c_n(S,0)\). It follows that \(\cE_{-1}(w,0)=2\cG(w)\).
\end{proof}

\begin{proof}[Proof of \cref{analyticrelation}]
Stokes' theorem for \(\langle f,\cE_\kappa\rangle\,dw\) as in \cite[proof of Proposition~3.5]{BF}, followed by extraction of the coefficient of \(s\) in \eqref{raising}, gives
\[
 \int_{-1/2}^{1/2}\langle f(x+iy_0),\cE_\kappa'(x+iy_0,0)\rangle\,dx
  =\frac12\int_{\cF_{y_0}}
       \langle f,\FP_{s=0}\cE_{\kappa-2}(w,s)\rangle\,d\mu .
\]
For \(d_Y>0\) the left side is, by \cref{genusone},
\[
 \sum_{\delta,m>0}c_f(-m,\delta)a'_{h+1}([m,\delta];0)
 +c_0\big(a'_h(S;0)+\tfrac12 a_h(S;0)\log y_0\big)+o(1).
\]
Negative modes of the Eisenstein series pair with the exponentially decreasing tail of \(f\). On the right, \cref{thetaSW} permits replacement of the finite part by \(\cG\), since the extra term pairs to zero in the limit by \eqref{orth}. For \(d_Y=0\) the parenthesis on the left is doubled by \eqref{constantone}, and the finite part on the right is \(2\cG\). Cancellation of the logarithms by \eqref{fub} gives \eqref{analrel}.
\end{proof}

\section{Restriction of Borcherds products to the integral cycle}\label{geometry}

\begin{proposition}\label[proposition]{geomprop}
For every \(f\in\mathcal M_{\lambda,\Delta}\) we have
\begin{equation}\label{geomrel}
 \sum_{\delta,m>0}c_f(-m,\delta)\cH_{h+1}([m,\delta])
    +c_0\cH_h(S,\boldsymbol\eta)
    +\frac12\int_Y\cI(f)\Omega^{d_Y}=0.
\end{equation}
\end{proposition}

The equation of a special divisor may vanish on a whole vertical component even for \(S[m,b]>0\). We compute the resulting Chern class on the summand with the specified moment before taking closures. This will place all boundary divisors arising from rational equivalences within the dimension bounds of \cref{boundary}.

For a representative \((\mu,b+M)\) of \(\delta\), consider the summand of the pullback of \(\cZ(t,\mu)\) to \(\cY\) determined by
\[
 t=m+Q_S(b),\qquad B(x,y_i)=B_S(b,e_i).
\]
For \(t>0\), each local branch on the normalization \(C^\nu\) of a component in \eqref{support} either contains that component or defines an effective Cartier divisor. Let \(e_C(m,\delta)\) be the degree of the union of the branches containing \(C\), and \(Z_C(m,\delta)\) the sum of the remaining divisors. Divisors on \(C^\nu\) are pushed forward when computing their heights.

\begin{lemma}\label[lemma]{cut}
On \(C^\nu\) the summand contributes \(\mathcal O(Z_C(m,\delta))\otimes\cL^{e_C(m,\delta)}\) to the divisor line.
If \(m>0\), then
\begin{equation}\label{cutid}
 \cH_{h+1}([m,\delta])=
 \sum_C n_C\big(H(Z_C(m,\delta))+e_C(m,\delta)H(C)\big).
\end{equation}
\end{lemma}
\begin{proof}
The branch equations are principal on \'etale charts, with conormal line \(\omega\), by \cite[Propositions~6.5.1--6.5.3]{HMP}. On a connected normal chart every pullback equation is either zero or a non-zero-divisor. The first kind of branch gives a finite \'etale part, since changes of charts permute the branches. The norm of its normal line gives the factor \(\cL^{e_C}\). The other equations give the canonical section of \(\mathcal O(Z_C)\).

For \(n>0\) we compute the derived intersection on \(\widetilde{\cX}\) in \eqref{repup}. By \cite[(5.2) and Proposition~A.4.4]{HM} intersecting with the extra divisor and selecting the given moments sends \(F^{h+1}\) into \(F^{h+2}\). Thus we may replace \(\mathfrak z_h(\widetilde{\cX})\) by the indicated sum of structure sheaves and then each \(\mathcal B\) by its normalization. The normalization pushforward commutes with this intersection by the projection formula for the two-term Cartier resolution.

On \(\mathcal B^\nu\) a proper intersection contributes its codimension-one lengths. On the containing part the differential vanishes, giving \([\mathcal O]-[\omega]\) and hence \(c_1(\cL)\) in codimension one. The calculation of \cite[Lemma~A.3.2]{HM} takes place here at the height-one points of a normal space. Comparing the two lines with their common intersection in the rational functions gives the order of a rational frame of \(\omega^\vee\) as the difference of the lengths. For a nontrivial action of the generic stabilizer we apply this calculation to a tensor power with trivial action and divide by the exponent.

Under \(\mathcal B^\nu\to C^\nu\) for \(C\) the image of \(\mathcal B\), the containing branches are detected at the generic point and the Cartier divisors are pulled back as Cartier divisors. Both contributions therefore push forward with the generic degree if \(\dim C=d\). If \(\dim C<d\), a proper intersection maps into a proper closed subset of \(C\), and the Chern term also pushes to zero by projection. On each branch of the intersection of moment \(S[m,b]\), division by \(e_a\) gives the multiplicities \(n_C\) of \eqref{support}.

For \(m>0\) a containing branch occurs only on a vertical \(C\), by transversality over \(\C\). Its Chern class can be evaluated on the closure, since each boundary correction pairs to zero with \(c_1(\cL)^{d-1}\) by \cref{boundary} applied to \(\cZ(S[m,b],(\mu,\boldsymbol\eta))\). This gives \(e_CH(C)\), including for \(d=1\). Combining \cite[Theorem~A.2.7]{HM} on \(\widetilde{\cX}\) with \cref{heightind} gives \eqref{cutid}. On the CM curve \eqref{cutid} is the definition of the divisor.
\end{proof}

To realize these intersections as the divisor of a Borcherds product, we lift \(f\) by theta contraction. We first assume \(n>0\). We use two distinct odd primes \(p\) with \(L_p\) self-dual, \(p\nmid |D|\) and \(2S\in\GL_h(\Z_p)\), so that the construction away from one prime determines the local height at the other. For either prime and \(N=p^a\) put
\[
 \Delta_{M,p}=N^{-1}M_p/NM_p,\qquad D_{NM}=D_M\oplus \Delta_{M,p},\qquad
 \vartheta_{\alpha,\xi}(w)=
  \sum_{\substack{b'\in(NM)^\vee\\b'\bmod NM=(\alpha,\xi)}}\e(w Q_S(b')) .
\]
The theta contraction of \cite[Lemma~4.2]{Gu} gives, for some \(a\), a presentation of every \(f\in M^!_\lambda(\rho_\Delta^\vee)\) as
\begin{equation}\label{lift}
 f_\delta=\sum_{(\mu,\alpha)\ {\rm over}\ \delta}
                   \sum_{\xi\in \Delta_{M,p}} f^\sharp_{\mu,\xi}\vartheta_{\alpha,\xi},
 \qquad
 f^\sharp\in M^!_{2-k}(\rho_D^\vee\otimes\rho_{\Delta_{M,p}}^\vee).
\end{equation}
The first sum is over the fibre in \(J^\perp\). In that proof the local splitting \(L_p\simeq M_p\perp\Lambda_p\) is obtained from a complex point of \(Y\). When \(Y\) is empty we obtain the same splitting because \(M_p=\Z_p^h\) is self-dual and the isometry with a complement of prescribed determinant over the residue field lifts by \cite[Corollary~5.17]{SP}. If \(m_0\) is the rank of the positive complement of \(NL\) in a self-dual enlargement, the Taylor vectors in \cite[(4.10)]{Gu} have weights \(m_0/2+j\). The scalar weights \(2-k-m_0/2-j\) used in the averaging are integral even for odd \(n\), since \(n+2+m_0\) is even. The rank and denominator arguments of that lemma give a spanning set with simultaneous rational lifts of bounded denominators at both primes. The conditions \(c_f(0,\delta)=0\) for \(\delta\ne0\) are rational, so the same assertion holds in their kernel. We impose \eqref{orth} on the final linear combination.

\begin{proof}[Proof of \cref{geomprop}]
For a rational lift as above we work over \(\Z[1/p]\). We use the common level and the splitting of the input in the proof of \cite[Proposition~4.1, pp.~19--20]{Gu}. The subgroup acting trivially on the Clifford module modulo \(p^e\), \(e\ge(n+2)a\), lies in \(C^0(NL_p)^\times\) by the monomial basis and fixes the tuple modulo \(N^2\). The cover is finite \'etale. At every \(q\ne p\) the Clifford lattices agree over \(\Z_q\) and the \(p\)-power isogeny extends by its kernel in the finite \'etale torsion. Thus \(L\) and \(NL\) give the same localized model, integrality conditions at \(q\) and tautological line \cite[\S\S6.3--6.4]{HMP}. On each open and closed part where the frame coordinates of \(\boldsymbol y\) are fixed, the projector formed with \((2S)^{-1}\) splits \(N^{-1}L_p/NL_p\). The ambient input is
\[
 f^\sharp_{\boldsymbol y}=f^\sharp\otimes\one_{\Lambda_p/N\Lambda_p}
       \quad\text{on }D_{NL},
\]
where \(\Lambda_p\) is now the perpendicular summand in this frame. The subgroup \(\Lambda_p/N\Lambda_p\) is its own annihilator. For \(h=0\) one can use \(f^\sharp=f\) at the original level.

Since \(NL\) is maximal away from \(p\), \cite[Theorem~9.1.1]{HMP} gives a rational section \(\psi\) of \(\omega^{c_{f^\sharp_{\boldsymbol y}}(0,0)}\) with
\begin{equation}\label{bor}
 \divi \psi=\sum_{t>0,\alpha'} c_{f^\sharp_{\boldsymbol y}}(-t,\alpha')\cZ_{NL}(t,\alpha'),
 \qquad -\log\|\psi\|^2=\Theta^{\rm reg}(f^\sharp_{\boldsymbol y}).
\end{equation}
We clear a common multiple and divide all divisors and logarithms by it.

The mixed moments in \eqref{bor} determine \(b'\in(NM)^\vee\) and \(m=t-Q_S(b')\). For \((\mu,\alpha)\) over \(\delta\) in \eqref{lift}, a fixed representative \((\mu_\delta,b_\delta+M)\) satisfies
\[
 b'-b_\delta\in\Z[1/p]^h,\qquad
 \mu-\mu_\delta=\boldsymbol\eta(b'-b_\delta)\quad\text{away from }p .
\]
The identification in \cite[proof of Proposition~4.1, (4.13)]{Gu} is subtraction of \(\boldsymbol y(b'-b_\delta)\). It is an isomorphism over every base by the additive coset conditions \cite[(6.4.9)--(6.4.11)]{HMP} and the integrality of the perpendicular coordinate at \(p\). Thus for \(m>0\) both terms of \cref{cut} have total coefficient \(c_f(-m,\delta)\). For \(m<0\) positivity of the special endomorphism space gives an empty intersection.

For \(m=0\) there is at most one extra vector on each geometric fibre, namely \(\boldsymbol y b'\). The projection forgetting the extra vector is therefore a closed immersion, being finite unramified and universally injective. For fixed \(\delta\) all projections give the same closed substack by the isomorphism above. On \(C^\nu\) the Cartier divisors consequently have the same lengths, or all contain the component and contribute the same line \(\cL\). Both contributions cancel for \(\delta\ne0\) by the constant term condition on \(f\).

For \(\delta=0\) we take \(b_\delta=0\). Every such branch contains the component. The term \(b'=0,\ t=0\) of the contraction has \(\xi=\alpha=0\) and \(\mu=0\) by anisotropy of \(D\). It accounts for the original weight \(c_{f^\sharp_{\boldsymbol y}}(0,0)\). Removing the remaining dependent factors gives the line
\[
 \omega^{c_{f^\sharp_{\boldsymbol y}}(0,0)}
 \otimes\cL^{-(c_0-c_{f^\sharp_{\boldsymbol y}}(0,0))}
 =\omega^{c_0}.
\]

On a horizontal \(C\) these are all the containing factors with nonzero total weight. Division by their local equations in the conormal frames gives a section \(\psi_C\) on \(C^\nu\). The quasi-pullback calculation \cite[\S9.2]{HMP}, in the form \cite[(4.15)]{Gu}, gives
\begin{equation}\label{finitepsi}
 \divi_C\psi_C=\sum_{\delta,m>0}c_f(-m,\delta)Z_C(m,\delta),
 \qquad -\log\|\psi_C\|^2=\cI(f).
\end{equation}
Indeed the normal equation \(B(z,x')\) of \cite[Proposition~6.5.3]{HMP} has squared norm \(e^\gamma\radz(x',z)\) by \eqref{metric}, so the removed factor has zero finite part. The remaining kernel on the perpendicular domain is \(y\theta\) by \eqref{lift}, with subtraction \(c_0\log y_0\) as in \eqref{I}. These equalities descend by taking norms and dividing by the degree of the cover.

On a vertical \(C\) one restricts the line of \eqref{bor}. By \cref{cut} and the same norm descent,
\begin{equation}\label{vertpsi}
 \sum_{\delta,m>0} c_f(-m,\delta)
  \big([Z_C(m,\delta)]+e_C(m,\delta)c_1(\cL)\big)
       =-c_0c_1(\cL)
 \quad\text{in }\operatorname{Pic}(C^\nu)_\Q .
\end{equation}
Either auxiliary prime distinct from the residue characteristic suffices.

For a horizontal \(C\) we must recover the height at the inverted prime. After a common power the sections from the two primes have ratio of absolute value one on every complex component by \eqref{finitepsi}. The ratio is constant there and hence belongs to the field of constants \(k_C\) of the generic fibre. For this constant \(a\), \(|\Nm_{k_C/\Q}(a)|=1\). On \(\widetilde C\) of \cref{heightprop}, which maps to \(\Spec\mathcal O_{k_C}\) by normality, the difference of the two divisor heights over \(p\) is the generic degree of \(\cL^{d_Y}\) over \(k_C\) times
\[
 \sum_{\mathfrak p\mid p}\ord_{\mathfrak p}(a)\log\#(\mathcal O_{k_C}/\mathfrak p)=0
\]
by projection. Boundary components contribute zero by \cref{boundary}, since their minimal images have dimension less than \(d_Y\) or are empty. Thus the second section computes the missing local height of the first.

Taking the linear combination that gives \(f\) imposes \eqref{orth}. The combined logarithm in \eqref{finitepsi} is integrable by \cref{analyticrelation}, and the interior horizontal divisors are special divisors on the perpendicular domain. By \cref{heightprop} on horizontal components and \eqref{vertpsi} paired with \(c_1(\cL)^{d-1}\log q\) on vertical components of characteristic \(q\), we obtain
\[
 \sum_{\delta,m>0}c_f(-m,\delta)
 \big(H(Z_C(m,\delta))+e_C(m,\delta)H(C)\big)
 +c_0H(C)+\frac12\int_{C(\C)}\cI(f)\Omega^{d_Y}=0 .
\]
Here the integral is zero for vertical \(C\). Summing with the multiplicities in \eqref{support} gives \eqref{geomrel} by \eqref{cutid}.

When \(n=0\), we apply the horizontal identity just proved to the selected normalized components of \(\cZ^*(S_*,0)\) in \cref{CMmodel}. There \(M=E_8\), \(J=D_M=0\), \(\Delta=D\) and \(\lambda=1\). With \(b=0\) the Cartier divisors are the prescribed CM divisors, and the perpendicular kernel is \eqref{thetaY} for the empty block by the level identification there. Summing over these components with their stack degrees proves \eqref{geomrel}.
\end{proof}

\begin{proof}[Proof of \cref{relprop}]
Substituting \eqref{analrel} in \eqref{geomrel} multiplies \(a'_{h+1}([m,\delta];0)\) by \(\vX/2\) if \(h=n\) and by \(\vX\) otherwise. With \eqref{defD} this is exactly \eqref{relation}.
\end{proof}

\section{Positive definite coefficients and descent in rank}

For a positive definite matrix \(T\) of size \(r\) write \(\mathcal V_T=(\Q^r,Q_T)\), where \(Q_T(c)=c^\ttt T c\) and \(B_T(c,c')=2c^\ttt T c'\). Let \(\Diff(T)\) be the set of finite places where \(V_p\) does not represent \(T\), and put
\[
 \Sigma_{\rm bad}=\{p:p\mid 2|D|\}.
\]
The set \(\Diff(T)\) is nonempty. Otherwise adjoining to \(\mathcal V_T\) the positive line determined by the determinant of \(V\) would change the Hasse invariant of \(V\) at infinity alone. A point in characteristic \(p\) gives representations away from \(p\) by its Tate realizations. On the analytic side each prime in \(\Diff(T)\) gives a zero of the Whittaker product by \cref{density}. Thus \(\mathcal R_r=0\) if \(|\Diff(T)|>1\). When there is only one such place, the semi-global formula determines the coefficient away from \(\Sigma_{\rm bad}\). We will use the transformation law of a form of weight one to deal with the remaining places.

\begin{lemma}\label[lemma]{goodprime}
If \(\Diff(T)\cap\Sigma_{\rm bad}=\varnothing\), then \(\mathcal R_r(T,\boldsymbol\mu)=0\) for every label.
\end{lemma}
\begin{proof}
Suppose \(\Diff(T)=\{p\}\) with \(p\notin\Sigma_{\rm bad}\). For \(n>0\) the semi-global formula of Li and Zhang \cite[Theorem~12.9.1]{LZ} applies. Their genus is \(r\), the hyperspecial Schwartz function at \(p\) is \(\one_{L_p^r}\), and the prime-to-\(p\) Tate conditions are the cosets of \cite[(6.4.9)--(6.4.11)]{HMP}. With \(x\circ x=Q(x)\id\), the fundamental matrix is \(T\). On a neat prime-to-\(p\) cover the intersection in \cite[(12.8.0.1)]{LZ} is the class of \eqref{repup} in the last filtration step. Its support is proper by \cref{boundary}, so the Euler characteristic sends each point sheaf to its residue degree. Multiplication by \(\log p\) and division by the degree of the cover give \(\cH_r\). This also applies to general \(p\)-admissible Schwartz functions by linearity after shrinking the prime-to-\(p\) level.

We determine the Haar constant of that theorem. Write \(\widetilde W\) for the Whittaker functions with the self-dual trace measures of \cite[(2.1)]{BY}. The change from independent entries is \(|2|_q^{r(r-1)/4}\) at \(q\), since the mixed entries have weight two. The Weyl element in \cite{BY} is \(w_r^{-1}\). Thus, writing \(f\) as a subscript for the finite product,
\[
 a'_r(T,\boldsymbol\mu;0)=\widetilde c_r\,\widetilde W'_{T,f}(0),
 \qquad \widetilde c_r=2^{r(r-1)/4}c_r(T,0).
\]
Here \(\sigma_r=0\) and \(\widetilde W_{T,p}(0)=0\).

Let \(K^{\rm o}\) be the image of \(K\) in \(\SO(V)(\A_f)\), and write \(\varphi^p\) for the factor of \(\varphi_{\boldsymbol\mu}\) away from \(p\). We write \(c_{\rm BY}(L)\) and \(c_{\rm BY}(L_p)\) for the global and local orbital constants of Bruinier and Yang. With their measures we have
\begin{equation}\label{Bocomp}
 B_{r,\infty}\widetilde c_r=-2,\qquad
 \frac{B_{r,\infty} c_{\rm BY}(L)}{\vol(K^{\rm o},d_Lh)}
        =\vX .
\end{equation}
The first equality is \cite[Remark~4.4 and (7.6)]{BY}. For the second, we evaluate the coherent theta integral at the moment of an integral basis of a nondegenerate rational hyperplane of \(V\), with the lattice indicator and the majorant Gaussian. The coefficient decreases rapidly since a nondegenerate hyperplane cannot be perpendicular to an isotropic line. On the orthogonal quotient the coherent formula used in \cref{radform} gives half its signed volume times the Whittaker product. Unfolding the single orbit with trivial stabilizer gives the same nonzero product times \(B_{r,\infty} c_{\rm BY}(L)/\vol(K^{\rm o},d_Lh)\) by \cite[Propositions~2.2 and 3.1]{BY}. Their form \cite[(3.2)]{BY} is \(\Omega\). The orthogonal volume is \(2\vX\), since \(\A_f^\times=\Q^\times\widehat\Z^\times\) and the stabilizer kernel on the spin side is \(\{\pm1\}\).

In the positive definite space obtained from \(\mathcal V_T\) by adjoining the determinant line, write \(\boldsymbol x\) for the standard tuple and \(J_T\) for its span over \(\Z_p\). We may assume \(T\) is \(p\)-integral, as otherwise both terms vanish by the support condition at \(p\). The local intersection on one component, including \(\log p\), is
\begin{equation}\label{localmass}
 (\log p)\,\partial\operatorname{Den}^\varepsilon(J_T)
   =\frac{\widetilde W'_{T,p}(0)}{\widetilde W_{T_u,p}(0)},
 \qquad
 \widetilde W_{T_u,p}(0)=\frac{\vol(K^{\rm o}_p,d_{L_p}h)}{c_{\rm BY}(L_p)}
\end{equation}
by \cite[Theorem~4.15.1, (3.4.1.1) and (3.4.9.2)]{LZ} and \cite[Proposition~2.3(1)]{BY}. Here \(\varepsilon\) is the signed discriminant character of \(L_p\) and \(T_u\) is any unimodular matrix of size \(r\). The normalizing factor in corank one is independent of \(T_u\), since \(\mathfrak h_p(V-T_u,s)=1\) in \eqref{unram}. The change of mixed coordinates is a unit at \(p\).

In \cite[Proposition~12.7.1 and proof of Theorem~12.9.1]{LZ} the stabilizer of \(\boldsymbol x\) is the rational center. Over each orthogonal coset away from \(p\), this center acts transitively on spin lifts with kernel \(\{\pm1\}p^\Z\). The action of \(p\) shifts the similitude valuation by two, leaving two components with equal intersection number \cite[\S4.5]{LZ}, \cite[(6.7)]{BY}. The factor \(1/2\) from \(\{\pm1\}\) therefore leaves one copy of \eqref{localmass}. The orbital integral away from \(p\), where the two spaces are identified, gives by \cite[Proposition~2.2]{BY} and \eqref{Bocomp}
\begin{align*}
 \cH_r(T,\boldsymbol\mu)
 &=\frac{\widetilde W'_{T,p}(0)}{\widetilde W_{T_u,p}(0)}
   \frac{\displaystyle\int_{\SO(V)(\A_f^p)}
        \varphi^p(g^{-1}\boldsymbol x)\,d_L g}
        {\vol(K^{{\rm o},p},d_Lh)}\\
 &=\frac{c_{\rm BY}(L)}{\vol(K^{\rm o},d_Lh)}\,\widetilde W'_{T,f}(0)
   =-\frac{\vX}2\,a_r'(T,\boldsymbol\mu;0).
\end{align*}

For \(n=0\) we apply the preceding calculation in dimension eight. In the notation of \cref{CMmodel}, \(T^*=(m)\oplus S_*\) has the same difference set as \(T=(m)\) by Witt cancellation. We use the Schwartz function
\[
 \varphi^*=\one_{\mu+\widehat L^*}\otimes\tau_*,
 \qquad (L^*)^\vee/L^*=D ,
\]
where \(\tau_*\) singles out the orbit \(K^*\boldsymbol y_*\) on the moment fibre of \(S_*\). At \(q\nmid 2|D|\), including \(p\), the characteristic function of \((L_q^*)^8\) suffices. Every integral frame spans a unimodular summand, so the frames are conjugate under the orthogonal group by \cite[Theorem~1.44]{SP}. A reflection in a unit vector of the complement adjusts the determinant before lifting to \(K_q^*\). At the other primes the orbit is compact open in the fibre and has an invariant compact open extension inside the integral tuples.

At neat prime-to-\(p\) level the selected cycle is finite \'etale over \(\Z_{(p)}\). Indeed it is proper by \cref{boundary}, and by \cite[Proposition~5.16 and Corollary~5.17]{MPspin} the eight differentials pair the tangent vectors in \(\operatorname{Hom}(\ell,\ell^\perp/\ell)\) with the eight vectors at the Hodge line \(\ell\). They are independent since the Gram determinant is one. The equations are a regular sequence, and the cycle is already the normalization of its generic fibre. Thus the ninth divisor with zero mixed moments cuts out the CM divisor, of height \(\cH_1((m),\mu)\) after descent.

Write \(a_j^*\) for \eqref{aj} on \(V^*\) with the finite Schwartz function in place of the coset indicator. The mass and the derivative satisfy
\begin{equation}\label{cmcomparison}
 v_{X^*}a_8^*(S_*,\tau_*;0)=\vX,\qquad
 (a_9^*)'(T^*,\varphi^*;0)=a_8^*(S_*,\tau_*;0)a'_1((m),\mu;0).
\end{equation}
For the first identity, the disintegration in \cref{thetaSW} for \(d_Y=0\) multiplies the mass in \eqref{mass} by the fractions of the local fibre measures selected by \(\tau_*\). These are the ratios of the Whittaker values by \eqref{padicdensity}. For the second, at \(q\ne p\) the orbit condition leaves precisely \(\mu+L_q\) on the perpendicular space. Consequently \eqref{condW} gives
\[
 W^{9,*}_{T^*,q}(0,\varphi_q^*)=
 \gamma_q(B_*)|\det(2S_*)|_q^{-1/2}\,
 W^{8,*}_{S_*,q}(0,\tau_{*,q}) W^1_{(m),q}(0,\mu).
\]
At \(p\) the same splitting at \(s=l\ge0\) gives complement \(L_p(l)\) in \(L_p^*(l)\), so the factorization holds in \(s\) by rationality in \(p^{-s}\). Only the derivative at \(p\) contributes. The finite scalars cancel the ratio of real constants as in \cref{genusone}, proving \eqref{cmcomparison}. Hence
\[
 \cH_1((m),\mu)=-\tfrac12v_{X^*}(a_9^*)'(T^*,\varphi^*;0)
              =-\tfrac12\vX a'_1((m),\mu;0).\qedhere
\]
\end{proof}

We now fix \(h=n\), so \(\lambda=\kappa=1\) and \eqref{orth} imposes no condition. For \(c_f(0)=0\), \cref{relprop,principal} give a modular form
\begin{equation}\label{errorform}
 F_{S,\boldsymbol\eta}(w)\in M_1(\rho_\Delta),\qquad
 [\e(mw)e_\delta]F_{S,\boldsymbol\eta}=\mathcal R_r([m,\delta])\quad(m>0)
\end{equation}
for every compatible block \((S,\boldsymbol\eta)\). The symmetry required in \cref{principal} follows by changing the sign of the first column. We first establish vanishing for blocks satisfying local conditions, then remove these conditions one prime at a time by finite Fourier inversion.

\Needspace{3\baselineskip}

\begin{lemma}\label[lemma]{supportinvert}
Suppose that, with all labels away from \(p\) fixed, the positive coefficients of \eqref{errorform} are supported on \(\zeta^\perp\) in \(\Delta_p\). Then the corresponding components are invariant under translation by \(\zeta\). If \(Q_\Delta(\zeta)\ne0\), they vanish.
\end{lemma}
\begin{proof}
Each component with zero positive coefficients is constant and therefore zero by its positive weight on a congruence subgroup. For the local form of the inversion argument of \cite[p.~57, (12.7)]{Gu}, note that \(\Delta\) comes from an even lattice of rank \(2n+2\) by \eqref{Delta}. The action on \(\C[\Delta]\) therefore factors through \(\prod_\ell\SL_2(\Z_\ell)\) with open kernel \cite[\S2.1]{ES}. By surjectivity of reduction for \(\SL_2(\Z)\) we can act by inversion at \(p\) alone. The finite Fourier transform in that variable is therefore supported on \(\zeta^\perp\), giving translation invariance. On this support translation changes the norm by \(Q_\Delta(\zeta)\), so the law under \(w\mapsto w+1\) gives the last assertion.
\end{proof}

At \(p\in\Sigma_{\rm bad}\) put
\begin{equation}\label{localrad}
 \mathfrak n_p=\operatorname{rad}(B\bmod p)\subset L_p/pL_p,\qquad
 \mathfrak n_p^0=\{\bar z\in \mathfrak n_p:Q(\bar z)=0\},\qquad s_p=\dim \mathfrak n_p .
\end{equation}
The pairing
\[
 (D_p/pD_p)\times \mathfrak n_p\longrightarrow\F_p,\qquad
 (\alpha,\bar z)\longmapsto B(\tilde\alpha,z)\bmod p
\]
is perfect. Indeed \(\bar z\mapsto z/p+L_p\) identifies \(\mathfrak n_p\) with \(D_p[p]\), so this follows from the discriminant pairing. Here \(\tilde\alpha\) is a lift to \(L_p^\vee\). Thus \(s_p\) is the minimal number of generators of \(D_p\). For odd \(p\), \(\mathfrak n_p^0=\mathfrak n_p\). At \(2\) the quadratic form is linear on \(\mathfrak n_2\) and \(s_2\equiv n\bmod 2\) since \(B\bmod 2\) is alternating. In particular
\begin{equation}\label{dyadicrank}
 s_p>n\quad\Longrightarrow\quad\dim \mathfrak n_p^0\ge n+1 .
\end{equation}

If the labels of a compatible block of size \(j\) generate \(D_p\), we select \(s_p\) columns whose labels form a basis modulo \(pD_p\). Let \(\Lambda_0\) be their span and \(G_{\Lambda_0}\) their bilinear matrix. There is a splitting
\begin{equation}\label{splitz}
 \Z_p^j=\Lambda_0\perp M_0,\qquad
 G_{\Lambda_0}^{-1}\in p M_{s_p}(\Z_p),\qquad
 \ker(\Lambda_0\to D_p)=G_{\Lambda_0}^{-1}\Z_p^{s_p},
\end{equation}
with zero labels and integral norms on \(M_0\). Indeed \(G_{\Lambda_0}c\) is integral for integral \(c\) precisely when its label pairs trivially with \(D_p\), hence when \(c\) has zero label. Such a \(c\) cannot be primitive. By Smith normal form \(G_{\Lambda_0}\) is invertible and all its elementary divisors have negative valuation. After subtracting a combination of the selected columns with the same label, each remaining column has integral pairings with \(\Lambda_0\). Its orthogonal projection to \(\Lambda_0\) then belongs to the displayed kernel. Subtracting the projection gives \eqref{splitz}. For \(D_p=0\) we take \(\Lambda_0=0\).

\Needspace{4\baselineskip}
\begin{definition}\label[definition]{localconditions}
We impose the following local condition on the fixed block of size \(n\) at \(p\in\Sigma_{\rm bad}\).
\begin{enumerate}[label=(\roman*)]
 \item If \(s_p\le n\), the labels generate \(D_p\) and \(M_0\) in \eqref{splitz} is unimodular for some choice of generators.
 \item If \(s_p>n\), the labels restrict to \(n\) independent linear forms on \(\mathfrak n_p^0\).
\end{enumerate}
For \(n=0\) the empty block satisfies the relevant condition.
\end{definition}

\begin{lemma}\label[lemma]{replocal}
Suppose the fixed block satisfies \cref{localconditions} at \(p\). For \(T=S[m,b]\) with \(\delta=[(\mu,b+M)]\) as in \eqref{Xdelta}, the following assertions hold.
\begin{enumerate}[label=(\roman*)]
 \item If \(s_p\le n\), then \(\Delta_p=0\) and \(V_p\) represents \(T\) whenever \(m\in\Z_p^\times\).
 \item If \(s_p>n\), there exists \(\zeta_p\in\Delta_p\) of nonzero norm such that \(V_p\) represents \(T\) whenever \(\delta_p\notin\zeta_p^\perp\).
\end{enumerate}
\end{lemma}

\begin{proof}
In case \textup{(i)} the kernel \(M_p\) of \(\boldsymbol\eta_p:\Z_p^n\to D_p\) is \(G_{\Lambda_0}^{-1}\Z_p^{s_p}\perp M_0\). Its dual is \(\Lambda_0\perp M_0\), so its discriminant has order \(|D_p|\). The graph \(J_p\) of \eqref{Delta} has this same order, and the corresponding even overlattice of \(L_p\perp(-M_p)\) is unimodular with discriminant module \(\Delta_p=0\). By \cite[Theorems~5.25 and 5.26]{SP} this unimodular lattice of rank \(2n+2\) splits off \(n\) hyperbolic planes and the remaining unimodular binary lattice represents all units. Witt cancellation gives \(V_p\simeq \mathcal V_{S,p}\perp V_{S,p}^\perp\), with \(V_{S,p}^\perp\) the resulting binary space.

In case \textup{(ii)}, by \eqref{dyadicrank} there is a nonzero \(\bar z\in \mathfrak n_p^0\) annihilated by the \(n\) labels. Thus \(\zeta_p=[(z/p,0)]\) belongs to \(J_p^\perp/J_p\), with nonzero norm by anisotropy of \(D_p\). If \(\delta_p\notin\zeta_p^\perp\), the first label pairs nontrivially with \(\bar z\). All \(r\) labels are then independent on \(\mathfrak n_p^0\).

Let \(L_p^\circ\subset L_p\) be the inverse image of \(\mathfrak n_p^0\) and let \(u:\Z_p^r\to V_p\) send the coordinate vectors to any lifts of the labels in \(L_p^\vee\). We apply Kneser's lifting theorem \cite[Theorem~5.15]{SP} to \((\Z_p^r,c\mapsto c^\ttt T c)\) with target module \(L_p^\circ\) and ideal \(\Z_p\). We have \(Q(L_p^\circ)\subset p\Z_p\), \(u(\Z_p^r)\subset (L_p^\circ)^\vee\), and \(Q(u(c))-c^\ttt T c\in\Z_p\) for every \(c\) by compatibility. The map
\[
 L_p^\circ\longrightarrow(\Z_p^r)^*,\qquad z'\longmapsto B(u(\,\cdot\,),z')
\]
is onto modulo \(p\) by independence on \(\mathfrak n_p^0\). The theorem gives an isometric map congruent to \(u\) modulo \(L_p^\circ\), thus realizing all the prescribed moments in the given cosets.
\end{proof}

\begin{lemma}\label[lemma]{goodtail}
If \((S,\boldsymbol\eta)\) satisfies \cref{localconditions} at every \(p\in\Sigma_{\rm bad}\), then \(F_{S,\boldsymbol\eta}=0\). Consequently \(\mathcal R_r\) vanishes on any pair admitting a choice of such a block in a local basis at each of these primes.
\end{lemma}
\begin{proof}
Let \(\Sigma_0\) be the primes in case \textup{(i)}. We first consider components with \(\delta_p\notin\zeta_p^\perp\) at every prime in case \textup{(ii)}. By \cref{replocal,goodprime} their positive coefficients vanish whenever the frequency is a unit at every \(p\in \Sigma_0\).

Each component has a principal level \(N\) prime to \(\Sigma_0\), since \(\Delta_p=0\) there and the unipotents and their conjugates generate \(\SL_2(\Z_p)\). For its adelization, invariance by \(N\widehat\Z\) in the upper unipotent restricts frequencies to \(N^{-1}\Z\). Integration over \([0,N)\times N\widehat\Z\) gives the classical coefficient times the weight-one automorphy factor and \(\e(mw)\). The negative coefficients vanish by holomorphy and the standard character has conductor \(\Z_p\) at \(p\in \Sigma_0\). Thus Zhang's vanishing criterion \cite[Lemma~13.6]{Zhang} gives zero for these components, also if \(\Sigma_0\) is empty.

Keeping the restrictions at the other primes, we now have support on \(\zeta_p^\perp\) at one prime in case \textup{(ii)}. By \cref{supportinvert} the entire vector there vanishes. Removing these restrictions in turn proves the first assertion. For the second, when \(r>1\) we multiply each local first column by a unit to make the basis have determinant one. The conditions on the last \(n\) columns are open, so simultaneous approximation by \(\SL_r(\Z)\) gives a single integral basis with the required block. For \(r=1\) the block is empty.
\end{proof}

We next vary the fixed block. The key point is to find, for any putative nonzero coefficient, a class of nonzero norm orthogonal to the whole support in \eqref{errorform}. At \(2\) the valuation of the norm ideal controls both the mixed pairings and the norm of this class.

\begin{proposition}\label[proposition]{vanish}
One has \(\mathcal R_r(T,\boldsymbol\mu)=0\) for all positive definite \(T\) and all labels.
\end{proposition}
\begin{proof}
For \(n=0\) the assertion follows from \cref{goodtail}. For \(n>0\), suppose we know vanishing whenever the block in \cref{localconditions} can be chosen locally at each prime of \(\Sigma'\subseteq\Sigma_{\rm bad}\). Fix \(p\in\Sigma'\). We retain the conditions at \(\Sigma'\setminus\{p\}\) throughout. As in \cref{goodtail}, an integral basis satisfying the retained conditions can approximate any chosen local basis of determinant one at \(p\).

First suppose \(s_p\le n\) and the full tuple of labels generates \(D_p\). If a nonzero coefficient \(\mathcal R_r\) occurs, choose one maximizing the rank \(j\) of the bilinear form on \(M_0\bmod p\) in \eqref{splitz} for the full tuple, allowing all choices of \(\Lambda_0\). Write
\[
 M_0=M_1\perp M_2,\qquad
 M_1\ \text{unimodular of rank }j,\qquad B_T(M_2,M_2)\subset p\Z_p .
\]
Necessarily \(j<n-s_p\). Otherwise \(M_1\) contains a unimodular summand of rank \(n-s_p\), by diagonalization at odd \(p\) and by splitting nonsingular planes modulo two at \(2\), where \(n-s_2\) is even. Together with \(\Lambda_0\) this would satisfy \cref{localconditions}. Thus \(M_2\) has rank at least two.

Among all choices attaining \(j\), we minimize the valuation \(t\) of the ideal generated by \(Q_T(M_2)\), and put \(a=\max(1,t)\). The ideal is nonzero since the moment is nonsingular, and \(t\ge0\). Polarization and the radical condition give
\begin{equation}\label{radpower}
 B_T(M_2,M_2)\subset p^a\Z_p .
\end{equation}
We choose a primitive \(y_*\in M_2\) with \(\ord_p Q_T(y_*)=t\), extend it to a basis, and move a different basis vector of \(M_2\) to the first column. The last \(n\) columns now include \(\Lambda_0,M_1,y_*\).

Let \(e_y\) denote the coordinate of \(y_*\) in the last \(n\) columns. After scaling the first column by a unit to obtain determinant one, we approximate integrally while retaining
\[
 \boldsymbol\eta_p e_y=0,\qquad \ord_p Q_S(e_y)=t,\qquad
 B_S(e_y,\Z_p^n)\subset p^a\Z_p .
\]
These conditions are open, and the chosen generators still give \eqref{splitz} and the indicated \(j\) columns after projection off \(\Lambda_0\) still span a unimodular summand, by continuity of the projections. Consequently
\begin{equation}\label{radlabel}
 \zeta=[(0,p^{-a}e_y)]\in\Delta_p,\qquad
 Q_\Delta(\zeta)=-p^{-2a}Q_S(e_y)\pmod{\Z_p}
\end{equation}
has nonzero norm since \(t-2a<0\).

Consider any nonzero positive coefficient of \eqref{errorform} for this fixed block. Its labels generate \(D_p\), and it retains the required blocks at all other primes of \(\Sigma'\). In the lattice with moment \(S[m,b]\) we split off the same \(\Lambda_0\) and the same unimodular summand. The residual bilinear form vanishes modulo \(p\) by maximality of \(j\), and its norm ideal is contained in \(p^t\Z_p\) by minimality of \(t\). Thus \eqref{radpower} holds for this new residual lattice. The projection of the first column to the residual lattice subtracts an integral combination of fixed columns by \eqref{splitz} and unimodularity. This does not change its pairing with \(e_y\) modulo \(p^a\). The projected column pairs with the residual projection of \(e_y\), so
\[
 B_S(b,e_y)\in p^a\Z_p,\qquad
 B_\Delta(\delta,\zeta)=-p^{-a}B_S(b,e_y)=0\pmod{\Z_p}.
\]
All positive coefficients are therefore supported on \(\zeta^\perp\). By \cref{supportinvert} and \eqref{radlabel} the form vanishes, contradicting the chosen coefficient.

For the remaining coefficients we regard the cosets as linear forms on
\[
 E_p=\begin{cases}\mathfrak n_p,&s_p\le n,\\ \mathfrak n_p^0,&s_p>n.\end{cases}
\]
In the first case vanishing is proved if these forms span \(E_p^\vee\), by Nakayama's lemma and the preceding argument. In the second case it holds if their rank is at least \(n\), by choosing \(n\) independent labels for the fixed block and applying the induction hypothesis at \(\Sigma'\).

We argue by decreasing rank of the image in \(E_p^\vee\). In the remaining cases we can choose the last \(n\) columns to span that image, a proper subspace \(\mathcal J\subset E_p^\vee\). For this fixed block every component with first label outside \(\mathcal J\) has zero positive coefficients by induction on the rank. Membership in \(\mathcal J\) is independent of the representative of \(\delta\). Choose \(0\ne\bar z\in E_p\) annihilated by \(\mathcal J\). Then \([(z/p,0)]\in\Delta_p\) is perpendicular to the remaining support and has nonzero norm by maximality of \(L_p\). Thus \cref{supportinvert} gives vanishing without the condition at \(p\). Starting with \cref{goodtail} and removing one prime at a time proves the proposition.
\end{proof}

\begin{proof}[Proof of \cref{main}]
By \cref{vanish}, \(\mathcal R_r=0\). If \(\mathcal R_{h+1}=0\), substituting the form with \(c_0=1\) of \cref{principal} in \eqref{relation} gives \(\mathcal R_h=0\) for every compatible block of size \(h\), including the empty block. Thus \eqref{compareall} gives \eqref{eqmain} for every coset and hence for all \(\varphi\) by linearity. The Fourier series converges to the derivative by smoothness on the real translation torus at a common level. The assertions about heights, convergence and independence follow from \cref{heightind,pairing}.
\end{proof}

\begin{proof}[Proof of \cref{volcor}]
In \eqref{defD} the height for the empty block is the self-intersection of the dual Petersson line. Substituting \(a_0=\beta\) and \(\beta(0)=1\) into \(\mathcal R_0=0\) gives
\[
 \hdeg\,\hc(\overline{\cL})^{n+1}
 =-\vX\beta'(0)=\frac{\vX}{2}\frac{m_r'(0)}{m_r(0)}.\qedhere
\]
\end{proof}

\section{Nonmaximal lattices}\label{nonmax}

For an inclusion \(L\subsetneq L^+\) into a maximal even lattice, we choose a prime \(p\) of strict inclusion and a nonzero linear form
\[
 \varpi:L^+_p/pL^+_p\longrightarrow\F_p,\qquad \varpi(L_p)=0 .
\]
Nakayama's lemma gives such a form. Rational approximation and clearing denominators give \(n\) vectors in \(L^+\) with positive definite moment \(S\). We put \(T=0\oplus S\), with \(S\) empty when \(n=0\).

The two Bruhat cells contributing to the coefficient at \(T\) depend differently on the first vector. To separate their contributions, put \(\varphi^+=\one_{(\widehat L^+)^r}\) and for \(c\in\F_p^\times\), \(\boldsymbol\epsilon\in\F_p^n\) define
\begin{equation}\label{restrictedphi}
 \varphi^+_{c,\boldsymbol\epsilon}(\boldsymbol x)
  =\varphi^+(\boldsymbol x)\,
    \one_{\varpi(x_1)=c}\prod_{i=1}^n\one_{\varpi(x_{i+1})=\epsilon_i}.
\end{equation}
Since \(L\subset L^+\subset L^\vee\), each function in \eqref{restrictedphi} is a sum of distinct coset indicators. Write \(W^r_{T,p}(s,\varphi)\) for \eqref{Wfin} with the \(p\)-component of \(\varphi\).

\begin{lemma}\label[lemma]{propiso}
There is a rational function \(\mathcal P_\varpi\), regular at \(1\) with \(\mathcal P_\varpi(1)>0\), such that
\begin{equation}\label{primitiveratio}
 W^r_{T,p}(s,\varphi^+_{c,\boldsymbol\epsilon})
 =\frac{(1-p^{-2s})\mathcal P_\varpi(p^s)}{(p-1)p^n}\,W^r_{T,p}(s,\varphi^+).
\end{equation}
\end{lemma}
\begin{proof}
At a sufficiently large integer \(s=l\), the integrals are the Fourier scalar times the moment densities on \(L_p^+(l)^r\) for \(L_p^+(l)=L^+_p\perp\mathbb H_p^l\), with \(\varpi\) extended by zero. The densities are continuous even at this singular moment by absolute convergence of the intertwining integral, which gives an integrable Fourier transform for every Schwartz function at the Weil point. In particular the substitution \(x_1\mapsto p x_1\) fixes \(T\) and scales source and moment measures by \(p^{-(n+2+2l)}\) and \(p^{-2-n}\), respectively. Thus the primitive part in the first column has fraction \(1-p^{-2l}\) of the unrestricted density.

Each primitive isotropic \(x_1\) pairs to a unit in \(L_p^+(l)\). Otherwise \(x_1/p\) would enlarge this maximal lattice, whose discriminant module is that of \(L^+_p\). Hence its line is regularly embedded, and the integral Witt theorem \cite[Remark~1.34 and Theorem~1.44]{SP} makes all such vectors equivalent, including at \(2\).

On the primitive part the tuple is independent, so we may integrate first over \(Q(x_1)=0\). The mixed equations put the other vectors in \(x_1^\perp\), with prescribed moment \(S\) on \(x_1^\perp/\Z_p x_1\) and free coordinates along \(x_1\). The inner density is independent of \(x_1\) by the preceding transitivity. All smooth isotropic residue classes have the same measure by the unit derivative. Let \(\mathcal P_\varpi(p^l)\) be the proportion of these classes with \(\varpi(x_1)\ne0\). Scaling \(x_1\) by units distributes these classes equally among \(c\ne0\). The free coordinates then give each \(\boldsymbol\epsilon\) a fraction \(p^{-n}\), proving the factor in \eqref{primitiveratio} at \(l\).

Let \(\mathfrak n_p^0\) be as in \eqref{localrad} for \(L^+\), and set \(\mathsf F=(L_p^+/pL_p^+)/\mathfrak n_p^0\). The smooth isotropic classes are the inverse images of the nonzero zeros of \(\mathsf F\perp\mathbb H_{\F_p}^l\). If \(\varpi\) is nonzero on \(\mathfrak n_p^0\), then \(\mathcal P_\varpi=1-1/p\). Otherwise let \(\mathsf F_0\) be its kernel on \(\mathsf F\). For a finite quadratic space \(\mathsf E\), write \(N(\mathsf E)\) for its number of zeros, including zero. Counting solutions of \(xy=a\) gives
\[
 N(\mathsf E\perp\mathbb H_{\F_p}^l)=N_{\mathsf E}(p^l),\qquad
 N_{\mathsf E}(\mathsf t)=p^{-1}|\mathsf E|\mathsf t^2+\big(N(\mathsf E)-p^{-1}|\mathsf E|\big)\mathsf t .
\]
Consequently, when \(\varpi|_{\mathfrak n_p^0}=0\),
\[
 \mathcal P_\varpi(\mathsf t)=\frac{N_{\mathsf F}(\mathsf t)-N_{\mathsf F_0}(\mathsf t)}{N_{\mathsf F}(\mathsf t)-1}.
\]
If \(\mathsf F\) contains a hyperbolic plane, its isotropic vectors span \(\mathsf F\), as seen from \(e,f,e+u-Q(u)f\) for \(u\perp e,f\). Then \(\mathcal P_\varpi(1)>0\). Otherwise \(\mathsf F\) is anisotropic of dimension one or two by \cite[Corollary~2.5]{SP}. Cancelling \(\mathsf t-1\) gives, respectively,
\[
 \mathcal P_\varpi(1)=\frac{p-1}{2p},\qquad \mathcal P_\varpi(1)=\frac{p-1}{p+1}.
\]
Continuation from large \(l\) as in \cref{localcond} proves \eqref{primitiveratio}.
\end{proof}

\begin{proof}[Proof of \cref{converse}]
In every coset of \eqref{restrictedphi}, the first entry has nonzero image under \(\varpi\). A rational tuple of moment \(0\oplus S\) has first vector isotropic in a negative definite plane, hence zero. No such tuple occurs in the Green current. Since the coset is nonzero on \(\ker T\), \eqref{defdegree} also omits the height and logarithmic term.

For \(\varphi^+\) write \(I^+(s),O^+(s)\) for the terms of ranks \(n,r\) in the Bruhat expansion with \(q^T\) removed. By \cref{radform} and the calculation of the two cells,
\[
 I^+(0)=c_n(S,0)W^n_{S,f}(0)\ne0,\qquad O^+(0)=-I^+(0)
\]
with \(I^+(0)=1\) if \(n=0\). Indeed for \(n>0\) the chosen tuple gives a nonempty complex cycle of nonzero signed volume for \(L^+\), so \eqref{mass} gives the first assertion. The second follows from incoherence.

The function \eqref{restrictedphi} annihilates the rank \(n\) term identically and changes only the factor at \(p\) in the open cell. Thus \cref{propiso} gives
\begin{equation}\label{singleratio}
 q^{-T} E'_T(\tau,0,\lambda_f(\varphi_{c,\boldsymbol\epsilon}^+)\otimes\Phi_k)
   =-\frac{2(\log p)\mathcal P_\varpi(1)}{(p-1)p^n} I^+(0).
\end{equation}
The right side is nonzero since \(\mathcal P_\varpi(1)>0\) and \(I^+(0)\ne0\). For \([L^+:L]=p\), each \(\varphi^+_{c,\boldsymbol\epsilon}\) is a single coset indicator. For arbitrary index the sum over \(c,\boldsymbol\epsilon\) is \(-2(\log p)\mathcal P_\varpi(1)I^+(0)\), and each sum in \eqref{restrictedphi} contains a coset that has nonzero derivative.
\end{proof}

In \eqref{explicitfailure} we take \(L^+=\Z^3\), which is maximal since its discriminant has absolute value two. With \(\varpi=z\bmod3\), the forms \(xy-z^2\) and \(xy\) have nine and five zeros over \(\F_3\), respectively, giving \(\mathcal P_\varpi(1)=1/2\). For \(S=(1)\) the odd primes in \eqref{unram} give
\[
 \prod_{q\ne2} W^1_{1,q}(0)=
 \frac{L(1,\chi_{-4})}{(1-2^{-2})\zeta(2)}=\frac{2}{\pi}.
\]
At \(2\) the self-dual measure of \(L^+_2\) is \(2^{-1/2}\). For fixed \(z\) the density of \(xy=1+z^2\) for product measure of unit volume is \((1+\ord_2(1+z^2))/2\), equal to \(1/2\) for even \(z\) and \(1\) for odd \(z\). Thus \(W^1_{1,2}(0)=\gamma_2(V)3/(4\sqrt2)\). By Weil reciprocity \(\gamma_2(V)=i^{-1/2}\), and \eqref{cj} gives \(c_1(1,0)=i^{-3/2}2^{5/2}\pi\). Hence \(I^+(0)=-6\). Taking \(c=1\), \(\boldsymbol\epsilon=0\) in \eqref{singleratio} gives \eqref{explicitfailure}.

\subsection*{AI Declaration}
The construction and proof were discovered by OpenAI's GPT-6.3 Astra under the direction of the author. The author takes full responsibility for the content.

\end{document}